\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage{array,booktabs,longtable}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Sandpile avalanches on periodic plane graphs are finite},pdfauthor={Yan Ru Pei},pdfkeywords={abelian sandpile, avalanches, uniform spanning tree, loop-erased random walk, periodic planar graphs, Beurling estimate}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\lmax}{\ell_{\max}}
\newcommand{\BG}{B_G}
\newcommand{\Bh}{\widehat B}
\newcommand{\LE}{\mathsf{LE}}
\newcommand{\Past}{\mathrm{Past}}
\newcommand{\MinSt}{\mathrm{MinSt}}
\newcommand{\cL}{\mathcal L}
\newcommand{\Ceff}{\mathcal C}
\newcommand{\one}{\mathbf 1}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Sandpile avalanches on periodic plane graphs are finite}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(G\) be a connected plane graph that is mapped onto itself by a rank-two lattice \(\Lambda\) of translations of the plane, acting on a proper embedding of \(G\). We show that the uniform measures on recurrent sandpiles of the wired graphs of any exhaustion of \(G\) converge weakly to a measure \(\mu_G\), and that, when one grain is added at a vertex \(o\) of a \(\mu_G\)-distributed sandpile, the radius \(\rho_o\) of the resulting avalanche satisfies \(\mu_G(\rho_o>M)\le C(\log(M+2))^{-a}\) for constants \(a>0\) and \(C<\infty\) that depend only on \(G\). In particular, avalanches are almost surely finite. This extends Bou-Rabee's theorem for \(\Z^2\) to the triangular and honeycomb lattices and to every other periodic plane graph. The proof is Bou-Rabee's, and we replace each of its inputs that is specific to \(\Z^2\). Kesten's Beurling estimate becomes a Beurling estimate with some positive exponent, which we prove from the functional central limit theorem and planarity. The reentry bound of Barlow and Masson for loop-erased random walk, which on \(\Z^2\) rests on a cone estimate, becomes a weaker bound proved from the last-visit form of loop erasure, one outward Beurling factor and the elliptic Harnack inequality. Lattice cycles in the energy estimate become periodic closed walks, and coordinate-monotone paths become graph geodesics in graph-distance balls. An ancillary script checks the combinatorial core of the reentry bound on sampled walks.
\end{abstract}
\section{Introduction}\label{sec:intro}

\subsection{Main result}

A \emph{sandpile} on a graph with a distinguished sink is a function \(\eta\) from the non-sink vertices to the integers. A vertex \(v\) is unstable if \(\eta(v)\ge\deg(v)\); it then \emph{topples}, sending one grain along each of its edges, and grains sent to the sink disappear. The abelian property of Dhar \cite{dhar90} says that the number of topplings at each vertex needed to stabilize a sandpile does not depend on the order of the topplings. Bak, Tang and Wiesenfeld \cite{btw87} introduced the model as an example of self-organized criticality.

We work with the following class of graphs.

\begin{definition}[Periodic plane graph]
A \emph{\(\Lambda\)-periodic plane graph} is a connected simple graph \(G=(V,E)\) together with a proper embedding in \(\R^2\) and a lattice \(\Lambda=\Z\lambda_1+\Z\lambda_2\subset\R^2\), with \(\lambda_1,\lambda_2\) linearly independent, such that every translation \(z\mapsto z+\lambda\), \(\lambda\in\Lambda\), maps the embedded graph onto itself. \emph{Proper} means that vertices are points, edges are arcs that meet only at common endpoints, and every bounded subset of \(\R^2\) meets finitely many vertices and edges \cite[\S6.5, pp.~198--199]{lp}.
\end{definition}

The square, triangular and honeycomb lattices are examples, and so is every graph obtained from a doubly periodic tiling of the plane. We identify a vertex with its position in \(\R^2\) and write \(|\cdot|\) for the Euclidean norm. For a vertex \(o\), a sandpile \(\eta\) on \(G\) with \(\eta(v)<\deg(v)\) for all \(v\), and the sandpile \(\eta+\delta_o\) obtained by adding one grain at \(o\), let \(u(x)\) be the number of topplings at \(x\) in the stabilization of \(\eta+\delta_o\), and let
\[
\rho_o:=\max\{|x-o|:u(x)>0\},
\]
with \(\rho_o=0\) if nothing topples and \(\rho_o=\infty\) if \(\eta+\delta_o\) does not stabilize by finitely many topplings. An \emph{exhaustion} of \(G\) is an increasing sequence of finite vertex sets \(V_N\) with union \(V\); the \emph{wired graph} of \(V_N\) is obtained from \(G\) by identifying all vertices outside \(V_N\) to a sink and deleting the loops at the sink.

\begin{theorem}\label{thm:main}
Let \(G\) be a \(\Lambda\)-periodic plane graph. For every exhaustion of \(G\), the uniform measures on recurrent sandpiles of the wired graphs converge weakly to a measure \(\mu_G\), which does not depend on the exhaustion. There are constants \(a=a(G)>0\) and \(C=C(G)<\infty\) such that every vertex \(o\) and every real \(M\ge0\) satisfy
\begin{equation}\label{eq:main}
\mu_G(\rho_o>M)\le C\bigl(\log(M+2)\bigr)^{-a}.
\end{equation}
In particular, \(\eta+\delta_o\) stabilizes for \(\mu_G\)-almost every \(\eta\).
\end{theorem}

The constants are uniform in \(o\) because \(V\) has finitely many \(\Lambda\)-orbits. For \(G=\Z^2\) the theorem is Bou-Rabee's \cite[Theorem~1.1]{br}, with other constants; there \(\mu_{\Z^2}\) is the measure of Athreya and J\'arai \cite{aj04}. The existence of \(\mu_G\) is not new: it follows from the theorem of J\'arai and Werning \cite{jw14}, in the form \cite[Theorem~6.4]{j18}, once the uniform spanning tree of \(G\) is known to have one end, and that follows from \cite[Theorem~10.36]{lp}; see Lemma~\ref{lem:oneend}.

\subsection{Background}

Athreya and J\'arai \cite{aj04} constructed the stationary sandpile measure on \(\Z^d\) as the limit of the stationary measures of finite boxes and asked whether avalanches are almost surely finite. J\'arai and Redig \cite{jr08} proved this for \(d\ge3\), using transience. Bhupatiraju, Hanson and J\'arai \cite{bhj} proved that in \(d=2\) the expected radius is infinite. Bou-Rabee \cite{br} proved that avalanches on \(\Z^2\) are almost surely finite, with the logarithmic tail bound \eqref{eq:main}. J\'arai's survey \cite{j18} explains the passage from \(\Z^d\) to general graphs whose wired uniform spanning forest has one-ended components \cite{jw14}, and records graphs on which avalanches are not finite in general: products \(\Z\times G_0\) with \(G_0\) finite \cite[p.~61]{j18}.

Bou-Rabee's argument has three parts. Waves of topplings and their description by two-component spanning forests (\cite{bhj} and the references there) reduce a large avalanche to a quantity \(\E[L_N^{-1}]\) defined through a single uniform spanning tree of a wired box, plus a tail term for the past of a vertex in the uniform spanning tree \cite[Proposition~3.1]{br}. A one-scale estimate based on an energy lower bound, a square-tiling variance bound and the Paley--Zygmund inequality shows that \(L_N\) is of order \(\log\ell\) at scale \(\ell\) with positive probability, whatever has been revealed of the tree inside the scale \cite[Proposition~5.1]{br}. Wilson's algorithm \cite{wilson} then iterates this estimate over scales \(\ell_1<\ell_2<\cdots\), each a fixed power of the previous one \cite[Proposition~3.2]{br}.

Most of this argument is written for finite planar multigraphs and holds verbatim on every periodic plane graph. The square lattice enters at the specific places listed in Section~\ref{sec:inventory}: the degree four in the wave lemmas, the Beurling estimate of Kesten \cite{kesten87} with exponent \(1/2\), the bound of Barlow and Masson \cite[Lemma~2.6]{bm} on the uniform spanning tree path between neighbours, which uses a cone estimate of Masson \cite{masson09}, lattice cycles and coordinate-monotone paths in the energy estimates, and the four edges at a vertex in the square-tiling argument. Theorem~\ref{thm:main} follows once each of these is replaced.

\subsection{What changes}

The replacements, in order of difficulty, are as follows.
\begin{itemize}
\item \emph{Reentry of loop-erased random walk} (Lemma~\ref{lem:reentry}). Barlow and Masson \cite[Lemma~2.4]{bm} bound by \(Ck^{-1}\) the probability that the loop erasure of a walk from \(B(x,n)\) returns to \(B(x,n)\) after leaving \(B(x,kn)\); their proof uses a cone estimate on \(\Z^2\). We prove \(Ck^{-\delta}\) without it. Following the excursions between \(B(x,n)\) and the complement of \(B(x,kn)\), the last-visit form of loop erasure \cite[p.~7]{bm} shows that the relevant prefix of the loop erasure does not change after the excursion that creates it; one outward Beurling factor and the elliptic Harnack inequality then suffice.
\item \emph{Beurling estimate} (Proposition~\ref{prop:beurling}). Kesten's exponent \(1/2\) on \(\Z^2\) \cite{kesten87} becomes some \(\delta_G>0\), by the classical argument: at each scale the walk closes a loop around the centre with probability bounded below, by the functional central limit theorem, and planarity forces the loop to meet every connected set that crosses the annulus.
\item \emph{Energy estimates} (Proposition~\ref{prop:onescale}, Lemma~\ref{lem:61}). The cycles along \(\partial[-j,j]^2\) become periodic closed walks around parallelograms, and the coordinate-monotone path becomes a geodesic in a graph-distance ball.
\item \emph{Degree} (Section~\ref{sec:proof}, Proposition~\ref{prop:variance}). The height four becomes \(\deg(o)\), and the square-tiling step goes around a vertex of degree at most \(\Delta\).
\end{itemize}
The weaker exponents change the windows between scales but not the form of \eqref{eq:main}; Section~\ref{rem:exponents} compares the exponents on \(\Z^2\).

The techniques are those of the cited works: the reduction to spanning trees, the one-scale estimate and the multiscale iteration are Bou-Rabee's \cite{br}; the structure of the estimate for the tree path between neighbours (Lemma~\ref{lem:ustpath}) and the last-visit form of loop erasure are taken from Barlow and Masson \cite{bm}; loop erasure is due to Lawler \cite{lawler80} and the algorithm to Wilson \cite{wilson}; planar duality, Nash-Williams' criterion and the one-end theorem for planar uniform spanning trees are used in the form of Lyons and Peres \cite{lp}; the measure \(\mu_G\) comes from the theorem of J\'arai and Werning \cite{jw14} in the form of J\'arai's survey \cite{j18}; the wave lemmas on general finite graphs are due to Bhupatiraju, Hanson and J\'arai \cite{bhj}; and the Harnack inequality is Delmotte's \cite{delmotte99}.

\subsection{Conventions}

Throughout, \(G\) is a \(\Lambda\)-periodic plane graph. We write \(d\) for the graph distance, \(B(x,R):=\{v\in V:|v-x|\le R\}\) for \(x\in\R^2\), and \(\BG(x,R):=\{v\in V:d(x,v)\le R\}\) for \(x\in V\). The letter \(P_y\) denotes the law of simple random walk \(S\) on \(G\) started at \(y\); the position at time zero counts as a visit. For a set \(A\) of vertices, \(\xi_A:=\inf\{t\ge0:S_t\in A\}\), and \(\sigma_A:=\inf\{t\ge0:S_t\notin A\}\). Constants \(c,C\) depend only on \(G\) unless stated otherwise and may change from line to line. Citations of the form \cite[(2.9)]{br} refer to displays of \cite{br}, version~2 on arXiv.

\section{Periodic plane graphs}\label{sec:setting}

This section collects the facts about \(G\) used below. Each follows from periodicity and planarity, and each holds, with the same proof, for a \(\Lambda\)-periodic plane multigraph without loops; we apply them also to the plane dual \(G^\dagger\) (Lemma~\ref{lem:dual}).

\subsection{Geometry}

\begin{lemma}[Bounded geometry]\label{lem:geometry}
The sets \(V/\Lambda\) and \(E/\Lambda\) are finite. Hence \(\Delta:=\max_v\deg(v)<\infty\), and \(\lmax\), the largest diameter of an edge arc, is finite. Moreover \(|B(x,R)|\le C(R+1)^2\) for \(x\in\R^2\) and \(R\ge0\).
\end{lemma}

\begin{proof}
A closed fundamental parallelogram of \(\Lambda\) is bounded, so it meets finitely many vertices and edges, and every vertex and every edge has a translate that meets it. The ball of radius \(R\) about \(x\) is covered by at most \(C(R+1)^2\) translates of the parallelogram.
\end{proof}

\begin{lemma}[Coarse connectivity]\label{lem:coarse}
There is \(c_1<\infty\) such that for all \(p,q\in\R^2\) some path of \(G\) starts within distance \(c_1\) of \(p\), ends within distance \(c_1\) of \(q\), and stays within distance \(c_1\) of the segment \([p,q]\). Consequently:
\begin{enumerate}
\item[(a)] \(|u-v|/\lmax\le d(u,v)\le C|u-v|+C\) for all vertices \(u,v\), and \(c(R+1)^2\le|\BG(x,R)|\) for \(x\in V\), \(R\ge0\);
\item[(b)] \(G\) has one end: for every finite \(F\subset V\), the set \(V\setminus F\) has exactly one infinite component;
\item[(c)] there is \(c_0<\infty\) such that, if \(\Bh(o,R)\) denotes the complement of the infinite component of \(V\setminus B(o,R)\) (the \emph{filled ball}), then \(\Bh(o,R)\subset B(o,R+c_0)\), and \(V\setminus\Bh(o,R)\) is connected.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a vertex \(v_0\) and, for \(\lambda\in\{\pm\lambda_1,\pm\lambda_2\}\), a path of \(G\) from \(v_0\) to \(v_0+\lambda\). Given \(p,q\), choose lattice points \(\mu_0,\dots,\mu_m\in\Lambda\) with \(\mu_{i+1}-\mu_i\in\{\pm\lambda_1,\pm\lambda_2\}\), \(m\le C|p-q|+C\), such that \(v_0+\mu_0\) is near \(p\), \(v_0+\mu_m\) is near \(q\) and every \(v_0+\mu_i\) is within bounded distance of \([p,q]\). Concatenating the translates by \(\mu_i\) of the fixed paths gives the claim. For (a), the first inequality holds because an edge moves by at most \(\lmax\). For the second, every vertex is within graph distance \(C\) of \(v_0+\Lambda\) by periodicity, and two vertices of \(v_0+\Lambda\) are joined by the concatenated path above. The volume bound follows from \(\BG(x,R)\supset B(x,(R-C)/C)\) and periodicity. For (b), let \(F\subset B(o,R)\). Two vertices outside \(B(o,R+C)\) are joined by a path that avoids \(B(o,R)\): run radially out to a large circle, along short chords of that circle, and radially in, using the paths above. So all vertices outside \(B(o,R+C)\) lie in one component of \(V\setminus F\), and every infinite component contains such vertices. For (c), the same radial paths show that a vertex \(v\) with \(|v-o|>R+c_0\), for suitable \(c_0\), is joined to infinity in \(V\setminus B(o,R)\). The complement of \(\Bh(o,R)\) is the unique infinite component of \(V\setminus B(o,R)\), hence connected.
\end{proof}

\begin{lemma}[Periodic closed walks]\label{lem:walks}
There are constants \(C_W,m_0,D_0,C_0\) and, for every vertex \(v_0\) and every integer \(j\ge1\), a closed walk \(W_j=W_j(v_0)\) of \(G\) with the following properties. Let \(\Pi_j:=v_0+[-j,j]\lambda_1+[-j,j]\lambda_2\).
\begin{enumerate}
\item[(a)] \(W_j\) has at most \(C_Wj\) steps, and every edge occurs in \(W_j\) at most \(m_0\) times.
\item[(b)] The trace of \(W_j\) (the union of its edge arcs) lies within distance \(D_0\) of \(\partial\Pi_j\).
\item[(c)] The winding number of \(W_j\) is \(1\) about every point of \(\Pi_j\) at distance more than \(D_0\) from \(\partial\Pi_j\), and \(0\) about every point at distance more than \(D_0\) from \(\Pi_j\).
\item[(d)] The traces of \(W_j\) and \(W_{j'}\) are disjoint when \(|j-j'|\ge C_0\).
\end{enumerate}
\end{lemma}

\begin{proof}
By periodicity it suffices to treat \(v_0\) in a finite set of orbit representatives and to translate. Fix paths \(p_1\) from \(v_0\) to \(v_0+\lambda_1\) and \(p_2\) from \(v_0\) to \(v_0+\lambda_2\). Starting at \(v_0-j\lambda_1-j\lambda_2\), let \(W_j\) follow \(2j\) consecutive translates of \(p_1\), then \(2j\) translates of \(p_2\), then \(2j\) reversed translates of \(p_1\), then \(2j\) reversed translates of \(p_2\); it returns to its start and runs counterclockwise (after exchanging \(\lambda_1\) and \(\lambda_2\) if necessary). The translates used are distinct, which gives (a) with \(m_0:=2(|p_1|+|p_2|)\). Each translate \(p_i+\mu\) lies within the diameter of \(p_i\) of the point \(v_0+\mu\in\partial\Pi_j\), which gives (b). Parametrize \(\partial\Pi_j\) so that the segment from \(v_0+\mu\) to \(v_0+\mu+\lambda_i\) corresponds to \(p_i+\mu\). The straight-line homotopy between \(W_j\) and \(\partial\Pi_j\) then stays within distance \(D_0\) of \(\partial\Pi_j\), so the two closed curves have the same winding number about every point at distance more than \(D_0\) from \(\partial\Pi_j\); this is (c). The boundaries \(\partial\Pi_j\) and \(\partial\Pi_{j'}\) are at distance at least \(c|j-j'|\), which gives (d).
\end{proof}

We use three topological facts.
\begin{enumerate}
\item[(T1)] The winding number of a closed curve \(\gamma\) about \(z\) is constant on each component of \(\R^2\setminus\gamma\). Hence a curve from \(z_1\) to \(z_2\) meets \(\gamma\) whenever the winding numbers of \(\gamma\) about \(z_1\) and \(z_2\) differ. In particular, if \(\gamma\) lies in the annulus \(\{s<|z-x|<4s\}\) and winds a nonzero number of times about \(x\), then every curve from \(\{|z-x|\le s\}\) to \(\{|z-x|\ge4s\}\) meets \(\gamma\).
\item[(T2)] In a closed rectangle, a curve from the left side to the right side meets every curve from the bottom side to the top side \cite[Lemma~2, p.~642]{maehara84}. The same holds in any closed annular sector \(\{r_1\le|z-x|\le r_2,\ |\arg(z-x)-\theta|\le\theta_0\}\) with \(\theta_0<\pi\), between a curve joining the two arcs and a curve joining the two radial sides, since polar coordinates map the sector homeomorphically onto a rectangle.
\item[(T3)] If the traces of two walks of \(G\) meet, the walks share a vertex. Indeed, a common point that is not a vertex lies in the interior of exactly one edge arc, since the embedding is proper, so both walks traverse that edge.
\end{enumerate}

\begin{lemma}[Faces and the dual graph]\label{lem:dual}
Every face of \(G\) (component of the complement of the embedded graph) is bounded and is bounded by finitely many edges, and the faces fall into finitely many \(\Lambda\)-orbits. Choosing a point in each face and an arc across each edge \(\Lambda\)-equivariantly, and deleting the loops (the duals of bridges), gives the plane dual \(G^\dagger\), a connected \(\Lambda\)-periodic plane multigraph without loops. A primal edge crosses only its own dual edge.
\end{lemma}

\begin{proof}
Let \(F\) be a face and \(z\in F\). Choose a vertex \(v_0\) and \(j\) so large that \(z\) is at distance more than \(D_0\) from \(\partial\Pi_j\) inside \(\Pi_j\). The face \(F\) is connected and disjoint from the trace of \(W_j(v_0)\), so by (T1) and Lemma~\ref{lem:walks}(c) the winding number of \(W_j\) is \(1\) on all of \(F\), and \(F\) lies within distance \(D_0\) of \(\Pi_j\). A bounded face is bounded by finitely many edges by properness; every face borders an edge and every edge borders at most two faces, so there are finitely many orbits of faces. The remaining assertions are the standard construction of the plane dual \cite[\S6.5, p.~199]{lp}, carried out equivariantly; \(G^\dagger\) is connected because any two faces are joined by a curve that crosses finitely many edges, each transversally.
\end{proof}

\begin{lemma}[Recurrence]\label{lem:recurrence}
Simple random walk on \(G\) and on \(G^\dagger\) is recurrent.
\end{lemma}

\begin{proof}
Fix a vertex \(o\) and \(D>\lmax\). The cutsets \(\Pi'_k:=\{uv\in E:|u-o|\le kD<|v-o|\}\), \(k\ge1\), are pairwise disjoint, separate \(o\) from infinity, and have \(|\Pi'_k|\le Ck\) by Lemma~\ref{lem:geometry}. So \(\sum_k|\Pi'_k|^{-1}=\infty\), and Nash-Williams' criterion \cite[\S2.5, (2.14), p.~37]{lp} gives recurrence. The same argument applies to \(G^\dagger\).
\end{proof}

\subsection{Central limit theorem and Harnack inequality}

\begin{lemma}[Functional central limit theorem]\label{lem:fclt}
There is a positive definite matrix \(\Sigma\) such that for every vertex \(y\) and \(T>0\), under \(P_y\), the process \(t\mapsto(\tilde S_{s^2t}-y)/s\), \(t\in[0,T]\), where \(\tilde S\) is the linear interpolation of \(S\), converges in law in \(C([0,T];\R^2)\) as \(s\to\infty\) to \(\Sigma^{1/2}W\), with \(W\) a standard planar Brownian motion. The law of \(S-y\) under \(P_y\) depends only on the \(\Lambda\)-orbit of \(y\).
\end{lemma}

\begin{proof}
The last assertion is periodicity. Let \(\mathcal A f(v):=\deg(v)^{-1}\sum_{w\sim v}(f(w)-f(v))\). The drift \(b:=\mathcal A(\mathrm{id})\) is \(\Lambda\)-periodic, and \(\sum_{v\in V/\Lambda}\deg(v)\,b(v)=0\) because each orbit of edges \(\{v,w\}\) contributes \((w-v)+(v-w)\). The quotient chain on \(V/\Lambda\) is finite, irreducible and reversible with respect to \(\deg\), so \(\mathcal A\varphi=-b\) has a \(\Lambda\)-periodic solution \(\varphi\), and \(\chi:=\mathrm{id}+\varphi\) is harmonic with \(\chi(v+\lambda)=\chi(v)+\lambda\) and \(\sup|\chi-\mathrm{id}|<\infty\). Then \(M_k:=\chi(S_k)-\chi(S_0)\) is a martingale with bounded increments. Each increment is a function of the step \((S_k\bmod\Lambda,\,S_{k+1}-S_k)\) of a finite irreducible Markov chain, so the ergodic theorem gives \(m^{-1}\sum_{k<m}\Delta M_k\Delta M_k^{\mathsf T}\to\Sigma\) almost surely. For \(M^{(s)}(t):=M_{\lfloor s^2t\rfloor}/s\) the jumps are at most \(C/s\) and the quadratic covariation at time \(t\) converges to \(t\Sigma\), so the martingale functional central limit theorem \cite[Ch.~7, Theorem~1.4, p.~339]{ek86} gives \(M^{(s)}\Rightarrow\Sigma^{1/2}W\) in the Skorokhod space. The limit is continuous, so the same holds for the linear interpolation in \(C([0,T];\R^2)\), and \(\sup|\chi-\mathrm{id}|<\infty\) transfers the convergence to \(S\). If \(a^{\mathsf T}\Sigma a=0\), then \(a\cdot\chi\) is constant along every edge, hence on the connected graph \(G\), which contradicts \(a\cdot\chi(v+\lambda)=a\cdot\chi(v)+a\cdot\lambda\) for some \(\lambda\) with \(a\cdot\lambda\ne0\).
\end{proof}

\begin{lemma}[Volume doubling and Poincar\'e inequality]\label{lem:vdpi}
There is \(C\) such that for every vertex \(x_0\), every real \(r\ge1\) and every \(f:V\to\R\), with \(B:=\BG(x_0,r)\) and \(\bar f:=|B|^{-1}\sum_{x\in B}f(x)\),
\[
|\BG(x_0,2r)|\le C|B|,\qquad \sum_{x\in B}(f(x)-\bar f)^2\le Cr^2\sum_{xy\in E:\ x,y\in\BG(x_0,2r)}(f(x)-f(y))^2.
\]
\end{lemma}

Coulhon and Saloff-Coste \cite[\S4, p.~698, and Proposition~4.2]{cs95} show that a Poincar\'e inequality of this type, with \(\BG(x_0,C'r)\) on the right for some \(C'\ge1\), holds on Cayley graphs of groups of polynomial growth and is invariant under isometry at infinity between weighted graphs of bounded degree. The square lattice is isometric at infinity to \(G\) in their sense \cite[p.~688]{cs95}, through the map that sends a vertex to a nearest point of \(\Z^2\) to its coordinates in the basis \(\lambda_1,\lambda_2\) (use Lemma~\ref{lem:coarse}(a)). This gives Lemma~\ref{lem:vdpi} with \(2r\) replaced by \(C'r\). For the form with \(2r\) that Delmotte's theorem uses, we give the classical path-counting argument directly.

\begin{proof}
The volume bound follows from Lemmas~\ref{lem:geometry} and~\ref{lem:coarse}(a). Fix a finite set \(F\) of orbit representatives of \(V\), and for \(u\in F\) and every vertex \(y\) fix a geodesic \(\gamma_{u,y}\). For \(x=u+\lambda\) set \(\gamma_{x,y}:=\gamma_{u,y-\lambda}+\lambda\), a geodesic from \(x\) to \(y\). If \(x,y\in B\), every vertex \(z\) of \(\gamma_{x,y}\) satisfies \(\min\{d(x,z),d(z,y)\}\le r\), hence \(d(x_0,z)\le2r\). By the Cauchy--Schwarz inequality,
\[
\sum_{x,y\in B}(f(x)-f(y))^2\le2r\sum_{e}(\nabla_ef)^2\,N(e),\qquad N(e):=\#\{(x,y)\in B^2:e\in\gamma_{x,y}\},
\]
where \(e\) runs over the edges with both endpoints in \(\BG(x_0,2r)\) and \(\nabla_ef\) is the difference of \(f\) across \(e\). If \(e\in\gamma_{x,y}\) with \(x=u+\lambda\), then \(e-\lambda\) is an edge of \(\gamma_{u,y-\lambda}\), and a nonzero translation fixes no edge, so the pair \((u,y-\lambda)\) and the edge \(e-\lambda\) of its geodesic determine \(\lambda\). Hence \(N(e)\le\sum_{u\in F}\sum_{y'\in\BG(u,2r)}|\gamma_{u,y'}|\le Cr^3\). Since \(\sum_{x\in B}(f(x)-\bar f)^2=(2|B|)^{-1}\sum_{x,y\in B}(f(x)-f(y))^2\) and \(|B|\ge cr^2\), the inequality follows.
\end{proof}

\begin{proposition}[Elliptic Harnack inequality]\label{prop:harnack}
There are \(A,C_H,r_H<\infty\) such that for every \(x\in\R^2\), every \(r\ge r_H\), and every function \(h\ge0\) on \(V\) that is harmonic at every vertex of \(B(x,Ar)\),
\[
\max_{B(x,r)}h\le C_H\min_{B(x,r)}h.
\]
The same holds on \(G^\dagger\).
\end{proposition}

\begin{proof}
Give \(G\) the weights \(\mu_{vw}:=1\) for every edge \(vw\) and \(\mu_{vv}:=\deg(v)\), so that \(m(v):=\sum_w\mu_{vw}=2\deg(v)\) and the associated Markov chain is the lazy simple random walk; its harmonic functions are those of simple random walk. With these weights, Lemma~\ref{lem:vdpi} gives Delmotte's volume regularity \(DV(C_1)\) and Poincar\'e inequality \(P(C_2)\) \cite[Definitions~1.1 and~1.2, pp.~183--184]{delmotte99}: the \(m\)-weighted mean minimizes \(\sum_x m(x)(f(x)-c)^2\) over \(c\), \(m\) is between \(2\) and \(2\Delta\), and balls of radius less than one are single vertices. The condition \(\Delta(\alpha)\) of \cite[Definition~1.3, p.~184]{delmotte99} holds with \(\alpha=1/(2\Delta)\). By \cite[Theorem~1.7, p.~189]{delmotte99}, the discrete-time parabolic Harnack inequality \(H(C_H)=H(0.99,0.01,0.1,0.11,100,C_H)\) holds. A function \(h\ge0\) harmonic at every vertex of \(\BG(x_0,R)\) is a time-independent nonnegative solution on \((\Z\cap[0,100R^2])\times\BG(x_0,R)\), so for \(R\ge198\) the inequality \(\sup_{Q_\ominus}u\le C_H\inf_{Q_\oplus}u\) of \cite[p.~189]{delmotte99} gives
\[
\max_{\BG(x_0,0.99R)}h\le C_H\min_{\BG(x_0,0.99R)}h.
\]
For \(x\in\R^2\) take a vertex \(x_0\) with \(|x-x_0|\le C\). By Lemma~\ref{lem:coarse}(a), \(B(x,r)\subset\BG(x_0,C'r)\) and \(\BG(x_0,2C'r)\subset B(x,Ar)\) for \(r\ge1\) and suitable \(C',A\); apply the last display with \(R=2C'r\).
\end{proof}

\section{The inputs specific to the square lattice}\label{sec:inventory}

Table~\ref{tab:inventory} lists every place where the proof in \cite{br} uses the square lattice, with its locator in version~2 of \cite{br}, and the replacement used here. Throughout the transfer, ``lattice edge'' becomes ``edge of \(G\)'', the boxes \([-N,N]^2\) of the exhaustion become the filled balls \(V_N:=\Bh(o,N)\) of Lemma~\ref{lem:coarse}(c) with the wired sink \(s_N\), and \(|\cdot|_\infty\)-boxes elsewhere become Euclidean or graph-distance balls as indicated.

\begin{center}
\footnotesize
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\caption{Inputs of \cite{br} that use \(\Z^2\), and their replacements.}\label{tab:inventory}\\
\toprule
Locator in \cite{br} & Input on \(\Z^2\) & Replacement on \(G\)\\
\midrule
\endfirsthead
\toprule
Locator in \cite{br} & Input on \(\Z^2\) & Replacement on \(G\)\\
\midrule
\endhead
\S2.1, p.~7 & \(T_N\to T\) weakly; \(T\) is a spanning tree with one end \cite{pemantle91,blps01} & Wired limit over any exhaustion \cite[Theorem~6.1, p.~58]{j18}; one tree by recurrence \cite[Exercise~10.3, p.~345]{lp}; one end by \cite[Theorem~10.36, p.~368]{lp} (Lemma~\ref{lem:oneend})\\
(2.1), p.~8 & Locality of \(\{\Past(x)\subset[-M,M]^2\}\) & Locality for Euclidean balls (Lemma~\ref{lem:oneend}(c))\\
(2.5), p.~8 & \(\mu_N\to\mu\) \cite[Theorem~1]{aj04} & \cite[Theorem~6.4, p.~59]{j18}, due to \cite{jw14} (Lemma~\ref{lem:oneend}(b))\\
\S3, p.~10 & \(S\) = origin, its four neighbours and \((r,0)\); the segment to \((r,0)\) & \(S=\{o\}\cup N(o)\cup\{z_r\}\) with \(|z_r-o|\in[r,r+C]\); \(U_r:=\{o\}\cup N(o)\cup\pi_r\), \(\pi_r\) a geodesic from \(o\) to \(z_r\) (Section~\ref{sec:proof})\\
Lemma~3.3, p.~10 & \(\Gamma_N\supset\Z^2\setminus[-N,N]^2\), connected & \(V\setminus V_N\) is connected for \(V_N=\Bh(o,N)\) (Lemma~\ref{lem:coarse}(c))\\
Lemma~4.1, p.~11 & Height four at the origin; \(\eta(x)\le3\); \((U\eta)(x)=\eta(x)-4+\deg(x,\Omega)\) & Height \(\deg(o)\); \(\eta(x)\le\deg(x)-1\); \((U\eta)(x)=\eta(x)-\deg(x)+\deg(x,\Omega)\)\\
\S4.1, p.~11 & \(\eta'(0)=3\); \cite[Definition~1, Lemma~2.7, Corollary~2.8]{bhj} & \(\eta'(o)=\deg(o)-1\); the cited statements of \cite{bhj} are for an arbitrary finite connected graph\\
(4.3), p.~12 & \(r+4\) vertices; every set containing \(0\) and missing a vertex of \(S\) has an edge of the segment-plus-\(S\) on its boundary & \(|U_r|\le Cr\); the same holds because \(U_r\) is connected and contains \(S\)\\
Lemma~4.2, p.~12 & The four neighbours of the origin lie in \(S\); ``at least four grains'' & \(N(o)\subset S\); at least \(\deg(x)\) grains\\
Lemma~4.3, p.~13 & \(P(\Past_T(x)\not\subset[-M,M]^2)\le C(M-r)^{-1/3}\), from duality \cite{blps01} and \cite[Lemma~2.6]{bm} & \(\le C(M-Cr)^{-\delta^\dagger/2}\) from Lemmas~\ref{lem:ustpath} and~\ref{lem:past} on \(G^\dagger\)\\
Proof of Proposition~3.1, pp.~13--14 & \(\{\rho\le M\}\) depends on heights in \([-M-1,M+1]^2\) & Heights in \(B(o,M+\lmax)\)\\
Proposition~5.1, pp.~14--15 & Boxes \([-2\ell+1,2\ell-1]^2\); \(A\) meets their complement; \(\Gamma\) meets \(\partial[-\ell,\ell]^2\) & Filled ball \(\Bh(o,2\ell-c_2)\); \(A\) meets \(V\setminus B(o,2\ell)\); \(\Gamma\) meets \(V\setminus B(o,\ell)\) (Proposition~\ref{prop:onescale})\\
Before Proposition~5.2, p.~14; \S7, p.~17 & \(D\subset\Z^2\), \(H\) planar & \(D\subset V\) finite and connected with connected complement; \(H\) planar by contraction (Proposition~\ref{prop:onescale}, Step~1)\\
(5.3), p.~15 & Cycles of \(8j\) lattice edges along \(\partial[-j,j]^2\); \(\E[L_{H_0}]\ge\frac12\log\ell\); \(m\le\ell^3\) & Periodic closed walks \(W_j\) (Lemma~\ref{lem:walks}); \(\E[L_{H_0}]\ge c_G\log\ell\); \(m\le C\ell^2\)\\
(5.4), p.~15 & The test function \(\min\{1,\max\{0,2-|x|_\infty/\ell\}\}\) & A Euclidean test function (Proposition~\ref{prop:onescale}, Step~3)\\
Lemma~6.1, p.~16 & Coordinate-monotone path in \([-2h,2h]^2\); \(32k\) edges at \(|\cdot|_\infty\)-distance \(k\) & Graph geodesic in \(\BG(o,2h)\); summation by parts over graph spheres (Lemma~\ref{lem:61})\\
Lemma~6.2, p.~16 & Boxes \([-h,h]^2\), \([-2h,2h]^2\); \(|w|_\infty=2h\le\ell\) & Graph balls; \(|w-o|\le2h\lmax\le\ell\) (Lemma~\ref{lem:62})\\
(6.1), p.~17 & Discrete Beurling estimate with exponent \(1/2\) \cite{kesten87}, in the form of \cite[Lemma~2.1]{lawler20}; windows \(\ell_i^6\); \(\ell_i=2^{(6\kappa)^i}\) & Proposition~\ref{prop:beurling} with exponent \(\delta\); windows \(\ell_i^q\), \(q=1+3/\delta\); \(\ell_{i+1}=\lceil C_d\ell_i^q\rceil^\kappa\) (Proposition~\ref{prop:multiscale})\\
Lemma~7.4, Step~3, p.~22; (7.7) & ``Since \(x\) has four edges''; constant \(21=3\cdot7\) & Going around a vertex of degree at most \(\Delta\); constant \(C(\Delta)\) (Proposition~\ref{prop:variance})\\
Proof of Theorem~1.1, p.~10 & \(r=\lfloor M^{1/6}\rfloor\) & \(r=\lfloor M^{\delta^\dagger/4}\rfloor\), with \(\delta^\dagger\le1\) (Section~\ref{sec:proof})\\
\bottomrule
\end{longtable}
\end{center}

\paragraph{Unchanged steps.} The following parts of \cite{br} are stated for finite connected multigraphs, for root sets with finite complement, or for planar finite networks, and apply verbatim to \(G\) and to the wired graphs \(V_N\): Section~2.1 apart from (2.1); Section~2.2, including Lemma~2.1 and (2.2)--(2.4); Section~2.3, including (2.6), (2.7) and Lemma~2.2; Section~2.4, (2.8)--(2.10); Lemma~3.3 with the change listed; the injection (4.2), the definition of \(L_N\), and the joining argument in the proof of Lemma~4.2; Step~4 of the proof of Proposition~5.1 (the Paley--Zygmund inequality); and in Section~7, Lemmas~7.1--7.3 and Steps~1, 2 and~4 of the proof of Lemma~7.4. We use \(\nu_{A,\Gamma}\), the count \(\cL(\cdot)\) of edges to vertices joined to \(\Gamma\), and the minimal subtree \(\MinSt\) as defined in \cite[\S\S2.1, 2.3]{br}, with ``lattice edges'' read as edges of \(G\). We write \(\Ceff(A\leftrightarrow\Gamma)\) for effective conductance with unit conductances \cite[\S2.4]{br}.

\section{A Beurling estimate with some exponent}\label{sec:beurling}

On \(\Z^2\), Kesten's estimate \cite{kesten87} bounds by \(C(r/R)^{1/2}\) the probability that a walk started near a connected set leaves a large ball before hitting the set; \cite[(6.1)]{br} uses it in the form of \cite[Lemma~2.1]{lawler20}. On a general periodic plane graph we prove the same bound with some exponent \(\delta>0\), by the classical argument: at each scale the walk closes a loop around the centre with probability bounded below.

\begin{lemma}[A loop at every scale]\label{lem:loop}
There are \(p_0>0\) and \(s_0<\infty\) such that for every \(x\in\R^2\), every \(s\ge s_0\) and every vertex \(y\) with \(|y-x|\in[2s,2s+\lmax]\), with \(P_y\)-probability at least \(p_0\) there are times \(a<b<\sigma_{B(x,4s)}\) with \(S_a=S_b\) such that the closed walk \(S[a,b]\) has its trace in the annulus \(\{s<|z-x|<4s\}\) and winding number \(1\) about \(x\).
\end{lemma}

\begin{proof}
Measure lengths in units of \(s\) and centre at \(x\). Let \(\theta_u\) be the angle of \(y-x\), \(\theta_0:=0.3\), and let \(Q\) be the closed annular sector \(\{1.5s\le|z-x|\le3.5s,\ |\arg(z-x)-\theta_u|\le\theta_0\}\). Let \(\psi\) be the continuous template path, parametrized at unit speed on an interval \([0,T_\psi]\) with \(T_\psi\le30\), that starts at \((y-x)/s\), moves radially in to radius \(1.4\), radially out to radius \(3.6\), back in to radius \(2.5\), and then counterclockwise along the circle of radius \(2.5\) through the angle \(2\pi+2\theta_0\). Let \(E\) be the event that \(\sup_{t\le T_\psi}|(\tilde S_{s^2t}-x)/s-\psi(t)|<0.05\).

On \(E\), and for \(s_0\) so large that \(\lmax\le0.05s\), the trace of \(S[0,s^2T_\psi]\) stays within \(0.1s\) of \(s\psi\), hence in \(\{1.3s\le|z-x|\le3.7s\}\); in particular \(\sigma_{B(x,4s)}>s^2T_\psi\). At radius at least \(1.3s\), a deviation of at most \(0.1s\) changes the angle by at most \(\arcsin(0.1/1.3)<0.08\), so the continuously lifted angle of the trace stays within \(0.08\) of that of \(\psi\). During the outward radial leg, the trace therefore contains a curve inside \(Q\) from the arc of radius \(1.5s\) to the arc of radius \(3.5s\). Near the end of the circular leg, it contains a curve inside \(Q\) from the radial side at angle \(\theta_u-\theta_0\) to the side at angle \(\theta_u+\theta_0\), along which the lifted angle runs from \(\theta_u+2\pi-\theta_0\) to \(\theta_u+2\pi+\theta_0\). By (T2) these two curves meet, and by (T3) there are times \(a\) in the radial leg and \(b\) in the circular leg (up to one step) with \(S_a=S_b\). The lifted angle at time \(a\) is within \(0.08\) of \(\theta_u\), and at time \(b\) within \(\theta_0+0.08\) of \(\theta_u+2\pi\). So the change of angle along the closed walk \(S[a,b]\) lies in \((2\pi-0.38,2\pi+0.38)\subset(\pi,3\pi)\); being \(2\pi\) times the winding number, it equals \(2\pi\).

It remains to bound \(P_y(E)\) from below uniformly. The template depends only on \(c:=(|y-x|/s,\theta_u)\in[2,2.1]\times[0,2\pi]\), and \(\varphi_c:=\psi-\psi(0)\) depends continuously on \(c\) in the supremum norm. Choose a finite set \(\{c_i\}\) such that every \(c\) has some \(c_i\) with \(\|\varphi_c-\varphi_{c_i}\|_\infty<0.025\). For each \(i\), the event that \(\Sigma^{1/2}W\) stays within \(0.025\) of \(\varphi_{c_i}\) on \([0,T_\psi]\) has positive probability, since Brownian motion with nondegenerate covariance stays in any open tube around a continuous path started at \(0\) with positive probability. The event that \((\tilde S_{s^2\cdot}-y)/s\) stays within \(0.025\) of \(\varphi_{c_i}\) is contained in \(E\) and is an open condition, so by Lemma~\ref{lem:fclt} and the portmanteau theorem its probability is at least half the Brownian probability for \(s\ge s_0\). Since \(V\) has finitely many orbits and there are finitely many \(c_i\), this gives \(P_y(E)\ge p_0>0\) uniformly.
\end{proof}

\begin{proposition}[Beurling estimate]\label{prop:beurling}
There are \(\delta=\delta_G\in(0,1]\) and \(C<\infty\) such that for all \(x\in\R^2\) and \(1\le r\le R\), every connected set \(A\subset V\) with a vertex in \(B(x,r)\) and a vertex outside \(B(x,R)\), and every \(y\in B(x,r)\),
\[
P_y\bigl(\sigma_{B(x,R)}<\xi_A\bigr)\le C(r/R)^\delta.
\]
\end{proposition}

\begin{proof}
Let \(r':=\max\{r,s_0\}\), \(s_j:=8^jr'\), and \(J:=\#\{j\ge0:4s_j\le R\}\). Let \(T_j\) be the first time with \(|S-x|\ge2s_j\); then \(|S_{T_j}-x|\in[2s_j,2s_j+\lmax]\), and \(\sigma_{B(x,4s_j)}\le T_{j+1}\) because \(4s_j<2s_{j+1}\). For \(j<J\), the set \(A\) contains a path of \(G\) from a vertex of \(B(x,r)\subset\{|z-x|\le s_j\}\) to a vertex outside \(B(x,R)\), which lies in \(\{|z-x|\ge4s_j\}\). If the loop of Lemma~\ref{lem:loop} at scale \(s_j\), started at time \(T_j\), is completed, then by (T1) its trace meets the trace of this path, and by (T3) the walk visits \(A\) before \(\sigma_{B(x,4s_j)}\le\sigma_{B(x,R)}\). The trials at \(j=0,\dots,J-1\) start at successive stopping times, so the strong Markov property gives
\[
P_y(\sigma_{B(x,R)}<\xi_A)\le(1-p_0)^J\le C(r'/R)^{\delta}\le C'(r/R)^\delta,\qquad\delta:=\min\Bigl\{1,\frac{\log(1/(1-p_0))}{\log8}\Bigr\}.\qedhere
\]
\end{proof}

Decreasing \(\delta\) keeps the estimate true, so we may and do assume \(\delta\le1\), and likewise \(\delta^\dagger\le1\) for the exponent \(\delta^\dagger\) of \(G^\dagger\). On \(\Z^2\) one may take \(\delta=1/2\) by Kesten's estimate; any \(\delta>0\) suffices below.

\section{Reentry of loop-erased random walk}\label{sec:reentry}

Loop erasure is taken in chronological order \cite{lawler80}, in the last-visit form of \cite[p.~7]{bm}: for a path \(\lambda[0,m]\), let \(s_0:=\max\{t:\lambda(t)=\lambda(0)\}\) and \(s_i:=\max\{t:\lambda(t)=\lambda(s_{i-1}+1)\}\), and let \(\LE(\lambda):=(\lambda(s_0),\lambda(s_1),\dots)\), ending at \(\lambda(m)\). Thus every vertex \(v\) of \(\LE(\lambda)\) has a \emph{last-visit time} \(t_v\), the time of the last visit of \(\lambda\) to \(v\), and these times increase along \(\LE(\lambda)\).

\begin{lemma}[Reentry]\label{lem:reentry}
There is \(C<\infty\) such that for all \(x\in\R^2\), integers \(n\ge1\) and \(k\ge2\), every nonempty \(K\subset V\setminus B(x,4kn)\) and every \(S_0\in B(x,n)\), with \(\xi:=\xi_K\) and \(\zeta:=\LE(S[0,\xi])\),
\[
P\bigl(\zeta\text{ has a vertex outside }B(x,kn)\text{ followed along }\zeta\text{ by a vertex in }B(x,n)\bigr)\le Ck^{-\delta}.
\]
\end{lemma}

By Lemma~\ref{lem:recurrence}, \(\xi<\infty\) almost surely. On \(\Z^2\), \cite[Lemma~2.4, p.~9]{bm} gives the bound \(Ck^{-1}\); its proof uses the cone estimate \cite[Proposition~3.5]{masson09} in its last step. The proof below uses no cone estimate and no separation lemma.

\begin{proof}
Write \(B_n:=B(x,n)\) and \(B_{kn}:=B(x,kn)\), and let \(\mathcal R\) be the event of the lemma. Define the excursions: \(\tau_1\) is the first time outside \(B_{kn}\); \(\rho_j\) is the first time after \(\tau_j\) in \(B_n\); \(\tau_{j+1}\) is the first time after \(\rho_j\) outside \(B_{kn}\). Every time at which \(S\) is outside \(B_{kn}\) lies in some \([\tau_j,\rho_j)\). Since \(K\cap B(x,4kn)=\emptyset\), we have \(\xi>\tau_1\), and \(\xi\) lies in some \([\tau_j,\rho_j)\). Let \(J:=\#\{j:\rho_j<\xi\}\). On \(\{\rho_j<\xi\}\), if \(\LE(S[0,\rho_j])\) has a vertex outside \(B_{kn}\), let \(\Lambda_j\) be its prefix up to and including its first vertex outside \(B_{kn}\); otherwise \(\Lambda_j\) is undefined. Let
\[
\mathcal G_j:=\{\rho_j<\xi,\ \Lambda_j\text{ is defined, and }S[\rho_j,\xi]\cap\Lambda_j=\emptyset\}.
\]

\emph{Step~1 (prefix agreement).} Let \(\lambda\) be a path, \(m'<m\), and let \(u_0,\dots,u_p\) be the first \(p+1\) vertices of \(\LE(\lambda[0,m])\) or of \(\LE(\lambda[0,m'])\). Suppose that for each \(i\le p\) the last visits of \(\lambda[0,m]\) and of \(\lambda[0,m']\) to \(u_i\) occur at the same time \(s_i<m'\). Then \(\LE(\lambda[0,m])\) and \(\LE(\lambda[0,m'])\) agree on their first \(p+1\) vertices. Indeed, both start at \(\lambda(0)=u_0\); if both agree up to \(u_i\), \(i<p\), with the common last-visit time \(s_i<m'\), then both continue with \(\lambda(s_i+1)\), which is \(u_{i+1}\).

\emph{Step~2 (the event lies in \(\mathcal G_J\)).} On \(\mathcal R\), let \(y\) be the first vertex of \(\zeta\) outside \(B_{kn}\) and \(z\) a later vertex of \(\zeta\) in \(B_n\). Then \(t_y<t_z<\xi\), because \(S_\xi\in K\) is the last vertex of \(\zeta\) and \(K\cap B_n=\emptyset\). Since \(S_{t_y}=y\notin B_{kn}\), we have \(t_y\in[\tau_{j_0},\rho_{j_0})\) for some \(j_0\), and the first entrance to \(B_n\) after \(t_y\) is \(\rho_{j_0}\le t_z<\xi\). Every vertex of \(\zeta\) up to \(y\) has its last visit in \(S[0,\xi]\) at a time at most \(t_y<\rho_{j_0}\), which is then also its last visit in \(S[0,\rho_{j_0}]\). By Step~1 with \(\lambda=S[0,\xi]\) and \(m'=\rho_{j_0}\), the loop erasure \(\LE(S[0,\rho_{j_0}])\) begins with \(\zeta[0..y]\), whose only vertex outside \(B_{kn}\) is its last one; so \(\Lambda_{j_0}=\zeta[0..y]\). These vertices are not visited after \(t_y\), so \(S[\rho_{j_0},\xi]\) misses \(\Lambda_{j_0}\), and \(\mathcal G_{j_0}\) holds.

\emph{Persistence:} \(\mathcal G_j\cap\{\rho_{j+1}<\xi\}\subset\mathcal G_{j+1}\), with \(\Lambda_{j+1}=\Lambda_j\). Indeed, on \(\mathcal G_j\) the walk visits no vertex of \(\Lambda_j\) during \([\rho_j,\rho_{j+1}]\), so the last visits to these vertices in \(S[0,\rho_{j+1}]\) and in \(S[0,\rho_j]\) occur at the same times, all before \(\rho_j\). Step~1 with \(\lambda=S[0,\rho_{j+1}]\), \(m'=\rho_j\) and \(u_0,\dots,u_p\) the vertices of \(\Lambda_j\) shows that \(\LE(S[0,\rho_{j+1}])\) begins with \(\Lambda_j\), whose first vertex outside \(B_{kn}\) is its last. So \(\Lambda_{j+1}=\Lambda_j\), and \(S[\rho_{j+1},\xi]\subset S[\rho_j,\xi]\) misses it. Iterating from \(j_0\) to \(J\) gives \(\mathcal R\subset\mathcal G_J\), so
\[
P(\mathcal R)\le\sum_{j\ge1}P(\{J=j\}\cap\mathcal G_j).
\]

\emph{Step~3 (one excursion).} On \(\{J=j\}\cap\mathcal G_j\), after \(\rho_j\) the walk first leaves \(B_{kn}\) at \(\tau_{j+1}<\xi\) (it must, to reach \(K\)) without visiting \(\Lambda_j\), and then reaches \(K\) before returning to \(B_n\). The set \(\Lambda_j\) is \(\mathcal F_{\rho_j}\)-measurable and connected, contains \(S_0\in B_n\) and a vertex outside \(B_{kn}\), and \(S_{\rho_j}\in B_n\). Let \(p(u):=P_u(\xi_K<\xi_{B_n})\), and let \(p_{\max}\) and \(p_{\min}\) be its maximum and minimum over the possible landing points \(u\), the vertices outside \(B_{kn}\) adjacent to \(B_{kn}\), which satisfy \(|u-x|\in(kn,kn+\lmax]\). By the strong Markov property at \(\rho_j\) and at \(\tau_{j+1}\), and Proposition~\ref{prop:beurling} with \(r=n\) and \(R=kn\),
\[
P(\{J=j\}\cap\mathcal G_j\mid\mathcal F_{\rho_j})\le\one\{\rho_j<\xi\}\,P_{S_{\rho_j}}\bigl(\sigma_{B_{kn}}<\xi_{\Lambda_j}\bigr)\,p_{\max}\le\one\{\rho_j<\xi\}\,Ck^{-\delta}p_{\max}.
\]
Each completed excursion returns to \(B_n\) before \(K\) with probability at most \(1-p_{\min}\), so \(P(\rho_j<\xi)\le(1-p_{\min})^j\). Hence
\[
P(\mathcal R)\le Ck^{-\delta}p_{\max}\sum_{j\ge1}(1-p_{\min})^j\le Ck^{-\delta}\,p_{\max}/p_{\min},
\]
where the right side is read as \(0\) if \(p_{\max}=0\).

\emph{Step~4 (Harnack).} The function \(p\ge0\) is harmonic at every vertex of \(B(x,4kn)\setminus B_n\). Let \(A,C_H,r_H\) be as in Proposition~\ref{prop:harnack}, let \(\rho:=kn/(4A)\), and place \(N_0:=\lceil8\pi A\rceil+1\) points \(z_i\) on the circle of radius \(kn\) about \(x\), with consecutive points at distance less than \(\rho\). Then \(B(z_i,A\rho)\subset\{3kn/4\le|v-x|\le5kn/4\}\), which lies in the region of harmonicity because \(n<3kn/4\). Assume that \(\rho\ge\max\{r_H,2\lmax\}\) and that \(\rho\) is so large that every Euclidean ball of radius \(\rho/2\) contains a vertex. Then every landing point lies in some \(B(z_i,\rho)\), because \(\rho>2\lmax\), and consecutive balls \(B(z_i,\rho)\), \(B(z_{i+1},\rho)\) share a vertex. Proposition~\ref{prop:harnack} applied along the chain of balls gives \(p_{\max}\le C_H^{2N_0}p_{\min}\), and Step~3 gives \(P(\mathcal R)\le Ck^{-\delta}\). Otherwise \(kn\le C\), so \(k\le C\), and the bound \(P(\mathcal R)\le1\le Ck^{-\delta}\) is trivial.
\end{proof}

The constant depends on \(G\) only through \(\delta\) and the constant of Proposition~\ref{prop:beurling} and through \(A,C_H,r_H\). The deterministic part of the proof, Steps~1 and~2, is checked on sampled walks by the ancillary script described in Appendix~\ref{app:check}.

\begin{remark}\label{rem:reentry}
On \(\Z^2\), with \(\delta=1/2\), Lemma~\ref{lem:reentry} gives \(Ck^{-1/2}\), weaker than the bound \(Ck^{-1}\) of \cite[Lemma~2.4]{bm}: the proof of \cite{bm} uses a Beurling factor both inward and outward together with the cone estimate, while the proof above uses only the outward Beurling factor after the last return. Barlow and Masson also sketch a lower bound \(ck^{-\delta'}\), for some \(\delta'>0\), for the reentry of the infinite loop-erased walk on \(\Z^2\) \cite[Remark~2.5, p.~10]{bm}, so a power of \(k\) is the right form of the bound.
\end{remark}

\section{The uniform spanning tree}\label{sec:trees}

By Lemma~\ref{lem:recurrence} and \cite[Exercise~10.3, p.~345]{lp}, the wired and free uniform spanning forests of \(G\) coincide and are a single spanning tree \(T\), the uniform spanning tree of \(G\); likewise for \(G^\dagger\). By \cite[Theorem~6.1, p.~58]{j18}, for every exhaustion \((V_m)\) of \(G\) by finite vertex sets, the uniform spanning tree \(T_m\) of the wired graph of \(V_m\) converges weakly to \(T\).

\begin{lemma}[Tree path between nearby vertices]\label{lem:ustpath}
For every \(D<\infty\) there is \(C<\infty\) such that for all vertices \(x,w\) with \(|x-w|\le D\) and all \(R\ge1\),
\[
P\bigl(\text{the path }\gamma_T(x,w)\text{ in }T\text{ is not contained in }B(x,R)\bigr)\le CR^{-\delta/2}.
\]
The same holds on \(G^\dagger\) with \(\delta^\dagger\) in place of \(\delta\).
\end{lemma}

The structure of the proof is that of \cite[Lemma~2.6, p.~11]{bm}: Wilson's algorithm \cite{wilson} with a loop-erased walk from \(x\) and a second walk from \(w\), the reentry lemma for the first and the Beurling estimate for the second.

\begin{proof}
We may assume \(R\ge4\) and \(D\ge1\), and we let \(n:=\lfloor R^{1/2}\rfloor\ge2\). The event \(\{\gamma_T(x,w)\subset B(x,R)\}\) is the event that the edges of \(T\) with both endpoints in \(B(x,R)\) connect \(x\) to \(w\), which depends on finitely many edges. So it suffices to bound the probability of its complement for \(T_m\), uniformly in all \(m\) with \(B(x,4R)\subset V_m\), and let \(m\to\infty\). Run Wilson's algorithm on the wired graph of \(V_m\) rooted at its sink \cite[Theorem~4.1, p.~99]{lp}: first \(\gamma:=\LE(S^x[0,\xi_K])\) with \(K:=V\setminus V_m\), and then an independent walk \(S^w\) from \(w\) until it hits \(\gamma\) or \(K\). The path \(\gamma_{T_m}(x,w)\) consists of the loop erasure of \(S^w\) up to its hitting point \(v\), followed by \(\gamma\) from \(v\) back to \(x\). It leaves \(B(x,R)\) only if one of the following occurs.
\begin{enumerate}
\item[(i)] \(S^w\) leaves \(B(x,n)\) before hitting the vertex set of \(\gamma\) (this includes the case that it reaches \(K\) first). That set is connected, contains \(x\), and contains a vertex outside \(B(x,n)\), namely the vertex of \(\gamma\) adjacent to \(K\). Proposition~\ref{prop:beurling} with \(r=D\) and \(n\) in place of \(R\) bounds the probability by \(C(D/n)^{\delta}\le CR^{-\delta/2}\).
\item[(ii)] \(S^w\) hits \(\gamma\) inside \(B(x,n)\) at a vertex \(v\) such that \(\gamma\) from \(x\) to \(v\) leaves \(B(x,R)\). Then \(\gamma\) has a vertex outside \(B(x,R)\supset B(x,n^2)\) followed by the vertex \(v\in B(x,n)\). Lemma~\ref{lem:reentry} with \(k=n\), which applies because \(K\cap B(x,4n^2)=\emptyset\), bounds the probability by \(Cn^{-\delta}\le CR^{-\delta/2}\).
\end{enumerate}
Otherwise the loop erasure of \(S^w\) stays in \(B(x,n)\subset B(x,R)\) and \(\gamma\) from \(v\) to \(x\) stays in \(B(x,R)\).
\end{proof}

\begin{lemma}[One end and the infinite-volume measure]\label{lem:oneend}
\begin{enumerate}
\item[(a)] \(T\) has one end almost surely.
\item[(b)] For every exhaustion of \(G\), the uniform measures on recurrent sandpiles of the wired graphs converge weakly to one measure \(\mu_G\).
\item[(c)] For a vertex \(x\) and a finite set \(B\ni x\) of vertices, \(\{\Past_T(x)\subset B\}\) is the event that some edge \(e\) at \(x\) has the component of \(x\) in \(T\setminus e\) contained in \(B\), and the same holds for \(T_m\) when \(B\subset V_m\). This event depends only on the edges with an endpoint in \(B\), so \(P(\Past_{T_m}(x)\subset B)\to P(\Past_T(x)\subset B)\).
\end{enumerate}
\end{lemma}

Here the past \(\Past_T(x)\) of \(x\) is the set of vertices whose paths to infinity in \(T\) pass through \(x\); since \(T\) has one end, it is the vertex set of the finite component of \(x\) in \(T\) minus the outgoing edge \(e_x\) of \(x\) \cite[pp.~7--8]{br}.

\begin{proof}
(a) The theorem of Lyons and Peres \cite[Theorem~10.36, p.~368]{lp} states: ``Suppose that \(G\) is a proper, simple, plane, recurrent network and \(G^\dagger\) its plane dual. Assume that \(G^\dagger\) is locally finite and recurrent. Then the uniform spanning tree on \(G\) has only one end a.s.'' Its hypotheses hold by Lemmas~\ref{lem:dual} and~\ref{lem:recurrence}. (b) By (a), every tree of the wired spanning forest has one end, and \cite[Theorem~6.4, p.~59]{j18}, due to J\'arai and Werning \cite{jw14}, gives the weak limit for every exhaustion. (c) If \(\Past_T(x)\subset B\), take \(e=e_x\). Conversely, for an edge \(e\ne e_x\) at \(x\), the component of \(x\) in \(T\setminus e\) contains \(e_x\) and the infinite part of \(T\) (for \(T_m\), the path to the sink), so it is not contained in the finite set \(B\subset V_m\). Exploring the component of \(x\) in \(T\setminus e\) inside \(B\) only examines edges with an endpoint in \(B\).
\end{proof}

\begin{lemma}[Tail of the past]\label{lem:past}
There is \(C<\infty\) such that \(P(\Past_T(x)\not\subset B(x,M))\le CM^{-\delta^\dagger/2}\) for every vertex \(x\) and every \(M\ge1\).
\end{lemma}

This replaces \cite[Lemma~4.3]{br}, whose proof we follow with Lemma~\ref{lem:ustpath} on \(G^\dagger\) in place of \cite[Lemma~2.6]{bm}.

\begin{proof}
Let \(U:=\Past_T(x)\) and let \(e_x\) be the outgoing edge of \(x\). If \(e_x\) is a bridge of \(G\), then \(U\) is the vertex set of the finite component of \(G\setminus e_x\) containing \(x\). The bridges of \(G\) fall into finitely many \(\Lambda\)-orbits, so these finite components have diameter at most some \(C_b\), and the event is empty for \(M>C_b\); this case is absorbed into the constant. Suppose now that \(e_x\) is not a bridge, so that its dual \(e_x^\dagger\) is an edge of \(G^\dagger\). By \cite[\S10.3, p.~353]{lp}, which applies because \(G^\dagger\) is locally finite (Lemma~\ref{lem:dual}), the uniform spanning forests of \(G\) and \(G^\dagger\) are dual, and by recurrence \(T^\dagger:=\{e^\dagger:e\notin T\}\) is the uniform spanning tree of \(G^\dagger\). The set \(U\) is finite and connected, and \(V\setminus U\) is connected (it is the infinite component of \(T\setminus e_x\)), so the edges between \(U\) and \(V\setminus U\) form a bond, and their duals form a simple cycle \(C^\dagger\) of \(G^\dagger\). All of these edges except \(e_x\) are absent from \(T\), so \(C^\dagger\) consists of \(e_x^\dagger\) and the path \(\gamma_{T^\dagger}(f_1,f_2)\) between the faces \(f_1,f_2\) on the two sides of \(e_x\). Every edge between \(U\) and \(V\setminus U\) crosses \(C^\dagger\) once, and no other primal edge crosses it, so \(U\) lies inside the Jordan curve \(C^\dagger\). If \(U\) contains a vertex \(p\) with \(|p-x|>M\), the ray from \(x\) through \(p\) leaves the inside of \(C^\dagger\) beyond \(p\), so \(C^\dagger\) has a point at distance more than \(M\) from \(x\), and \(\gamma_{T^\dagger}(f_1,f_2)\) has a dual vertex at distance more than \(M-C\) from \(f_1\). Lemma~\ref{lem:ustpath} on \(G^\dagger\), with \(|f_1-f_2|\le C\), and a sum over the at most \(\Delta\) choices of \(e_x\) give the bound.
\end{proof}

\section{The estimate at one scale}\label{sec:onescale}

\subsection{The variance bound}

We recall the setting of \cite[Proposition~5.2]{br} on \(G\). Let \(D\subset V\) be finite and connected with connected complement \(D^c\), let \(P\subset D\) be nonempty and connected, and let \(e\) be an edge from \(D^c\) to \(P\). Let \(H\) be the multigraph obtained from \(G\) by identifying \(D^c\) to a vertex \(\alpha\) and \(P\) to a vertex \(\beta\) and deleting the resulting loops, and let \(H_0:=H\setminus e\). The graph \(H\) is finite and planar: contract a finite connected subgraph of \(D^c\) that contains every vertex of \(D^c\) adjacent to \(D\) (it exists because \(D^c\) is connected), then contract \(P\), and delete loops; contracting connected subgraphs of a plane graph preserves planarity. Let \(L_{H_0}\) be the number of edges of \(H_0\) from \(\alpha\) to vertices joined to \(\beta\) in the uniform rooted spanning forest of \(H_0\) with roots \(\alpha\) and \(\beta\), let \(\phi\) be the voltage in \(H_0\) between \(\beta\) (voltage one) and \(\alpha\) (voltage zero), extended to \(V\) by zero on \(D^c\) and one on \(P\), and let \(m\) be the number of edges of \(H_0\) at \(\alpha\).

\begin{proposition}[{\cite[Proposition~5.2]{br} on \(G\)}]\label{prop:variance}
For \(D\), \(P\) and \(e\) as above, \(\E[L_{H_0}]\) is the energy of \(\phi\) in \(H_0\), and there is a constant \(C_V\) depending only on \(\Delta\) such that
\begin{equation}\label{eq:variance}
\operatorname{Var}(L_{H_0})\le C_V\,\E[L_{H_0}]\Bigl(1+\log\frac{m}{\E[L_{H_0}]}\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
The proof of \cite[Proposition~5.2]{br} in \cite[\S7]{br} uses only that \(H\) is a finite planar multigraph with \(H\setminus\{\alpha\}\) connected, except in Step~3 of the proof of \cite[Lemma~7.4]{br}, which uses that every vertex of \(D\setminus P\) has four edges. We redo that step for a vertex \(x\in D\setminus P\) with \(\deg_H(x)=\deg_G(x)\le\Delta\); the notation is that of \cite[\S7.2]{br}: \(f(x)\) is the value of \(F\) at the point with horizontal coordinate \(\phi(x)\) and the smallest vertical coordinate \(-G(v_0,v)\) among the faces \(v\) of \(H\) at \(x\), and the square \(Q(e')\) of an edge \(e'\) is the product of the interval between the voltages at its endpoints and the interval between the vertical coordinates of its two faces.

Let \(xy\) be an edge of \(H_0'\) that is neither \(e_j\) nor incident to \(\beta\), and let \(x\in D\setminus P\). List the faces and edges around \(x\) cyclically as \(f_0,e_1,f_1,\dots,e_{d-1},f_{d-1},xy\), where \(d=\deg_H(x)\) and \(f_0,f_{d-1}\) are the faces on the two sides of \(xy\). Let \(f_t\) be a face of smallest vertical coordinate. Going around \(x\) in the shorter direction, from \(f_0\) through \(e_1,\dots,e_t\) or from \(f_{d-1}\) through \(e_{d-1},\dots,e_{t+1}\), crosses at most \(\lfloor(\Delta-1)/2\rfloor\) edges. For each crossed edge \(e_i\), the points of horizontal coordinate \(\phi(x)\) and vertical coordinates those of \(f_{i-1}\) and \(f_i\) are two corners of \(Q(e_i)\), since \(f_{i-1}\) and \(f_i\) are the faces on the two sides of \(e_i\) and \(\phi(x)\) is the voltage at an endpoint of \(e_i\). Telescoping along the crossed edges shows that \(f(x)\) differs from the value of \(F\) at a corner of \(Q(xy)\) by at most the sum of \(\operatorname{osc}_{Q(e_i)}F\) over the crossed edges. For the endpoints \(\alpha_0,\alpha_1\) the difference is zero, as in \cite{br}. Hence \(|f(x)-f(y)|\) is at most a sum of at most \(1+2\lfloor(\Delta-1)/2\rfloor\) oscillations of \(F\) over squares of edges, and by the Cauchy--Schwarz inequality its square is at most \(1+2\lfloor(\Delta-1)/2\rfloor\) times the sum of their squares. A square \(Q(e')\) with \(e'=x'z'\) enters the bound for \(xy\) only if \(xy=e'\) or \(xy\) is another edge at \(x'\) or at \(z'\), so it enters for at most \(2\Delta-1\) edges. Hence \cite[(7.7)]{br} holds with \(21\) replaced by
\[
C(\Delta):=\bigl(1+2\lfloor(\Delta-1)/2\rfloor\bigr)(2\Delta-1),
\]
which equals \(3\cdot7=21\) for \(\Delta=4\). Steps~1, 2 and~4 of \cite[Lemma~7.4]{br} and \cite[Lemmas~7.1--7.3]{br} are unchanged, and the proof of \cite[Proposition~5.2]{br} then gives \eqref{eq:variance}.
\end{proof}

\subsection{The lower bound at one scale}

\begin{proposition}[{\cite[Proposition~5.1]{br} on \(G\)}]\label{prop:onescale}
There are \(\varepsilon>0\), \(c_G>0\), \(\ell_*<\infty\) and \(c_2\ge c_0+\lmax\) such that the following holds. Let \(\ell\ge\ell_*\) be real, \(o\) a vertex, and \(A,\Gamma\subset V\) disjoint sets whose union has finite complement, with \(o\in A\) and a neighbour of \(o\) in \(\Gamma\). Assume that \(A\) is connected and meets \(V\setminus B(o,2\ell)\), and that \(\Gamma\) is connected and meets \(V\setminus B(o,\ell)\). Then
\[
\nu_{A,\Gamma}\Bigl(\cL\bigl(A\cap B(o,2\ell)\bigr)\ge\tfrac{c_G}{4}\log\ell\Bigr)\ge\varepsilon.
\]
\end{proposition}

The hypothesis that \(A\) meets \(V\setminus B(o,2\ell)\) is what Step~1 needs: it implies that \(A\) meets the complement of the filled ball \(\Bh(o,2\ell-c_2)\subset B(o,2\ell-c_2+c_0)\subset B(o,2\ell)\).

\begin{proof}
We follow the four steps of the proof of \cite[Proposition~5.1]{br}.

\emph{Step~1 (domains).} The set \(\Gamma\) contains a path from a neighbour of \(o\) to a vertex outside \(B(o,\ell)\); let \(P\) be the vertex set of this path up to its first vertex outside \(B(o,\ell)\), so that \(P\subset B(o,\ell+\lmax)\), and let \(e\) be the edge from \(o\) to the first vertex of \(P\). Let \(D\) be the component of \(\Bh(o,2\ell-c_2)\setminus A\) that contains \(P\); it exists for \(\ell\ge c_2+2\lmax\). The set \(D\) is finite and connected. Its complement is connected: it is the union of \(A\), of \(V\setminus\Bh(o,2\ell-c_2)\), and of the other components of \(\Bh(o,2\ell-c_2)\setminus A\); the first two sets are connected (Lemma~\ref{lem:coarse}(c)) and meet because \(A\) meets \(V\setminus B(o,2\ell)\), and each of the other components is adjacent to one of them. Since \(c_2\ge c_0+\lmax\), we have \(D\subset B(o,2\ell-\lmax)\), so every edge from \(A\) to \(D\) has its endpoint in \(A\) inside \(B(o,2\ell)\). Since \(A\subset D^c\) and \(P\subset\Gamma\), \cite[Lemma~2.2]{br} shows that \(\nu_{D^c,P}\) is stochastically dominated by \(\nu_{A,\Gamma}\), and as in \cite[(5.2)]{br},
\begin{equation}\label{eq:52}
L_{H_0}=\cL(A)-1+\cL(D^c\setminus A)\qquad\text{under }\nu_{D^c,P}.
\end{equation}

\emph{Step~2 (energy).} By Proposition~\ref{prop:variance}, \(\E[L_{H_0}]\) is the energy of \(\phi\) in \(H_0\), that is, the sum of \((\phi(u)-\phi(v))^2\) over the edges \(uv\ne e\) of \(G\). Let \(W_j=W_j(o)\) be the closed walks of Lemma~\ref{lem:walks}, and let \(J_\ell:=\{j_1+iC_0:i\ge0\}\cap[j_1,c_3\ell]\), with \(j_1\) so large that \(o\), its neighbours and the edge \(e\) are at distance more than \(D_0\) from \(\partial\Pi_j\) inside \(\Pi_j\) for \(j\ge j_1\), and \(c_3>0\) so small that \(W_j\subset B(o,\ell-\lmax)\) for \(j\le c_3\ell\). For \(j\in J_\ell\), the walk \(W_j\) avoids \(e\) and winds once around \(o\) and its neighbours, and it winds zero times around every point outside \(B(o,\ell-\lmax)\). By (T1), the trace of a path in \(A\) from \(o\) to a vertex outside \(B(o,2\ell)\), and the trace of \(P\), from a neighbour of \(o\) to a vertex outside \(B(o,\ell)\), both meet the trace of \(W_j\); by (T3), \(W_j\) visits a vertex \(a\in A\), where \(\phi=0\), and a vertex \(p\in P\), where \(\phi=1\). The sub-walk of \(W_j\) from \(a\) to \(p\) has at most \(C_Wj\) steps, so by the Cauchy--Schwarz inequality the sum of \((\phi(u)-\phi(v))^2\) over its steps is at least \(1/(C_Wj)\). Every edge occurs in \(W_j\) at most \(m_0\) times, and the walks \(W_j\), \(j\in J_\ell\), have disjoint traces, so
\[
\E[L_{H_0}]\ge\sum_{j\in J_\ell}\frac{1}{m_0C_Wj}\ge c_G\log\ell\qquad(\ell\ge\ell_0),\qquad c_G:=\frac{1}{2m_0C_WC_0}.
\]
Moreover \(m\le\Delta|D|\le C\ell^2\), so \(1+\log(m/\E[L_{H_0}])\le C'\E[L_{H_0}]\) for \(\ell\ge\ell_0\), and \eqref{eq:variance} gives
\begin{equation}\label{eq:53}
\E[L_{H_0}^2]\le(1+C'C_V)\bigl(\E[L_{H_0}]\bigr)^2.
\end{equation}

\emph{Step~3 (the edges from \(D^c\setminus A\)).} An edge from \(D^c\setminus A\) to \(D\) starts in \(V\setminus\Bh(o,2\ell-c_2)\), because distinct components of \(\Bh(o,2\ell-c_2)\setminus A\) are not adjacent. By \cite[(2.7)]{br}, its endpoint \(y\in D\) is joined to \(P\) under \(\nu_{D^c,P}\) with probability at most \(P_y(\xi_{B(o,\ell+\lmax)}<\xi_{V\setminus\Bh(o,2\ell-c_2)})\). By \cite[(2.10)]{br}, the mean of \(\cL(D^c\setminus A)\) is therefore at most \(\Ceff(B(o,\ell+\lmax)\leftrightarrow V\setminus\Bh(o,2\ell-c_2))\). Applying \cite[(2.9)]{br} to
\[
g(z):=\min\Bigl\{1,\max\Bigl\{0,\frac{2\ell-c_2-|z-o|}{\ell-c_2-\lmax}\Bigr\}\Bigr\},
\]
which equals one on \(B(o,\ell+\lmax)\), vanishes outside \(B(o,2\ell-c_2)\) and hence on \(V\setminus\Bh(o,2\ell-c_2)\), changes by at most \(2\lmax/\ell\) along an edge, and is constant along all but \(C\ell^2\) edges, gives
\begin{equation}\label{eq:54}
\E_{\nu_{D^c,P}}\bigl[\cL(D^c\setminus A)\bigr]\le C_{5.4}.
\end{equation}

\emph{Step~4 (Paley--Zygmund).} Choose \(\ell_*\ge\ell_0\) with \(c_G\log\ell_*\ge2C_{5.4}\), and let \(\varepsilon:=1/(16(1+C'C_V))\). By \eqref{eq:52}, \(\cL(A)-1\) lies between \(0\) and \(L_{H_0}\) under \(\nu_{D^c,P}\), its mean is at least \(\E[L_{H_0}]-C_{5.4}\ge\E[L_{H_0}]/2\) by \eqref{eq:54}, and its second moment is at most \((1+C'C_V)(\E[L_{H_0}])^2\) by \eqref{eq:53}. The Paley--Zygmund inequality gives \(\nu_{D^c,P}(\cL(A)-1\ge\E[L_{H_0}]/4)\ge\varepsilon\). Every vertex joined to \(P\) lies in \(D\subset B(o,2\ell-\lmax)\), so \(\cL(A)=\cL(A\cap B(o,2\ell))\) under \(\nu_{D^c,P}\), and \(\E[L_{H_0}]/4\ge\frac{c_G}{4}\log\ell\). The count \(\cL(A\cap B(o,2\ell))\) is increasing in the set of vertices joined to the second root set, so the stochastic domination of Step~1 proves the proposition.
\end{proof}

\section{Many scales}\label{sec:multiscale}

\subsection{Roots added inside a ball}

The next lemma replaces \cite[Lemma~6.1]{br}, where a path that is monotone in the \(|\cdot|_\infty\)-norm joins a point of \(\partial[-2h,2h]^2\) to \([-h,h]^2\). On \(G\) we use graph-distance balls and a geodesic, along which the distance to \(o\) decreases by exactly one at each step. With Euclidean balls and a quasi-geodesic instead, the path could leave the larger ball and meet \(\Gamma'\) in the proof of Lemma~\ref{lem:62}.

\begin{lemma}\label{lem:61}
There are \(C_{6.1}<\infty\) and \(h_0\) such that for every integer \(h\ge h_0\), every vertex \(o\) and every vertex \(w\) with \(d(o,w)=2h\), the vertex set \(\pi\) of a geodesic from \(w\) to \(o\), cut at its first vertex in \(\BG(o,h)\), satisfies \(\pi\subset\BG(o,2h)\) and
\[
\Ceff\bigl(\BG(o,h)\cup\pi\leftrightarrow V\setminus\BG(o,2h)\bigr)\le C_{6.1}\log h.
\]
\end{lemma}

\begin{proof}
Along the geodesic, \(d(o,\cdot)\) decreases by one at each step, so \(\pi\subset\BG(o,2h)\). Let \(N(z):=\max\{0,2h+1-d(o,z)\}\), \(D_w(z):=1+d(w,z)\) and \(f:=\min\{1,3N/D_w\}\). Since \(d(o,w)=2h\), the triangle inequality gives \(N\le D_w\). The function \(f\) vanishes off \(\BG(o,2h)\); it equals one on \(\BG(o,h)\), where \(N\ge h+1\) and \(D_w\le3h+1\), and on \(\pi\), where \(N=D_w\). Both \(N\) and \(D_w\) are \(1\)-Lipschitz, so along an edge \(zz'\) with \(\max\{d(w,z),d(w,z')\}=k\ge1\) we have \(D_w\ge k\) at both endpoints and \(|f(z)-f(z')|\le6/k\). The number of such edges is at most \(\Delta\,|\{z:d(w,z)=k\}|\), and \(f\) vanishes at both endpoints of every edge with both endpoints at distance more than \(4h+1\) from \(w\), since there \(d(o,\cdot)>2h+1\). By \cite[(2.9)]{br} and summation by parts with \(|\BG(w,k)|\le C(k+1)^2\),
\[
\Ceff\bigl(\BG(o,h)\cup\pi\leftrightarrow V\setminus\BG(o,2h)\bigr)\le36\Delta\sum_{k=1}^{4h+2}\frac{|\BG(w,k)|-|\BG(w,k-1)|}{k^2}\le C\log h.\qedhere
\]
\end{proof}

\begin{lemma}[{\cite[Lemma~6.2]{br} on \(G\)}]\label{lem:62}
There is \(\kappa\in\mathbb N\) such that the following holds, with \(\varepsilon\) and \(c_G\) as in Proposition~\ref{prop:onescale}. Let \(K\subset V\) be finite and connected and \(\gamma\subset V\setminus K\) connected with finite complement, with \(o\in K\) and a neighbour of \(o\) in \(\gamma\). Let \(h\ge h_0\) be an integer and \(\ell\ge h^\kappa\) real, with \(\diam K\ge16\ell\). Let \(A\) and \(\Gamma\) be disjoint, with \(K\subset A\subset K\cup\BG(o,h)\) and \(\gamma\subset\Gamma\). Then
\[
\nu_{A,\Gamma}\Bigl(\cL\bigl(K\cap B(o,3\ell)\bigr)\ge\tfrac{c_G}{8}\log\ell\Bigr)\ge\varepsilon/2.
\]
\end{lemma}

Here and below \(\diam\) is the Euclidean diameter.

\begin{proof}
Let \(\kappa\) be an integer with \(h_0^\kappa\ge\ell_*\), \(\kappa\ge32C_{6.1}/(c_G\varepsilon)\), and \(h^\kappa\ge2h\lmax\) for \(h\ge h_0\). Since \(G\) is one-ended (Lemma~\ref{lem:coarse}(b)) and \(\gamma\) has finite complement, \(\gamma\setminus\BG(o,2h)\) has exactly one infinite component \(\Gamma'\), and \(\Gamma'\) has finite complement, because the finite components of \(\gamma\setminus\BG(o,2h)\) are adjacent to a finite set and \(G\) has bounded degree. Take a path in \(\gamma\) from a neighbour of \(o\) to \(\Gamma'\), and let \(w\) be its last vertex in \(\BG(o,2h)\). Then \(d(o,w)=2h\), and \(\Gamma'\) contains a neighbour of \(w\). Let \(\pi\) be given by Lemma~\ref{lem:61} for \(h\) and \(w\), and let \(A':=K\cup\BG(o,h)\cup\pi\). Then \(A'\) is connected, \(A'\cap\Gamma'=\emptyset\) (since \(K\cap\gamma=\emptyset\) and \(\BG(o,h)\cup\pi\subset\BG(o,2h)\)), \(A\subset A'\) and \(\Gamma'\subset\Gamma\), so \(\nu_{A',\Gamma'}\) is stochastically dominated by \(\nu_{A,\Gamma}\) by \cite[Lemma~2.2]{br}.

We apply Proposition~\ref{prop:onescale} at the vertex \(w\in A'\) with \(A'\) and \(\Gamma'\). The set \(\Gamma'\) is connected, unbounded and contains a neighbour of \(w\). Since \(|w-o|\le2h\lmax\le\ell\) and \(\diam K\ge16\ell\), the set \(K\) has a vertex at distance at least \(8\ell\) from \(o\), hence at distance more than \(2\ell\) from \(w\); so \(A'\) meets \(V\setminus B(w,2\ell)\), which is the hypothesis of Proposition~\ref{prop:onescale}. Since \(\ell\ge h_0^\kappa\ge\ell_*\), we get
\[
\nu_{A',\Gamma'}\Bigl(\cL\bigl(A'\cap B(w,2\ell)\bigr)\ge\tfrac{c_G}{4}\log\ell\Bigr)\ge\varepsilon.
\]
As in \cite[proof of Lemma~6.2]{br}, \cite[(2.7) and (2.10)]{br} and Lemma~\ref{lem:61} bound the mean of \(\cL(A'\setminus K)\) under \(\nu_{A',\Gamma'}\) by \(\Ceff(\BG(o,h)\cup\pi\leftrightarrow V\setminus\BG(o,2h))\le C_{6.1}\log h\), because \(A'\setminus K\subset\BG(o,h)\cup\pi\subset A'\) and \(\Gamma'\cap\BG(o,2h)=\emptyset\). By Markov's inequality and \(\ell\ge h^\kappa\),
\[
\nu_{A',\Gamma'}\Bigl(\cL(A'\setminus K)>\tfrac{c_G}{8}\log\ell\Bigr)\le\frac{8C_{6.1}\log h}{c_G\log\ell}\le\frac{8C_{6.1}}{c_G\kappa}\le\frac\varepsilon4.
\]
Since \(B(w,2\ell)\subset B(o,3\ell)\), we have \(\cL(A'\cap B(w,2\ell))\le\cL(K\cap B(o,3\ell))+\cL(A'\setminus K)\). So \(\cL(K\cap B(o,3\ell))\ge\frac{c_G}{8}\log\ell\) with \(\nu_{A',\Gamma'}\)-probability at least \(\varepsilon-\varepsilon/4\ge\varepsilon/2\), and the domination transfers this to \(\nu_{A,\Gamma}\).
\end{proof}

\subsection{The inverse moment}

\begin{proposition}[{\cite[Proposition~3.2]{br} on \(G\)}]\label{prop:multiscale}
There are \(a>0\) and \(C<\infty\) such that for every finite connected \(K\subset V\) and every connected \(\gamma\subset V\setminus K\) with finite complement that contains a neighbour of a vertex of \(K\),
\[
\E_{\nu_{K,\gamma}}\bigl[\cL(K)^{-1}\bigr]\le C\bigl(\log(\diam K+2)\bigr)^{-a}.
\]
\end{proposition}

\begin{proof}
We follow \cite[\S6.2]{br}, with windows \(\ell^q\) in place of \(\ell^6\). Choose \(o\in K\) with a neighbour in \(\gamma\); all constants are uniform in \(o\). Let \(q:=1+3/\delta\), let \(C_d\ge1\) be such that \(B(o,t)\subset\BG(o,C_dt)\) for \(t\ge1\) (Lemma~\ref{lem:coarse}(a)), and define scales by \(\ell_1\) large, \(h_i:=\lceil C_d\ell_i^q\rceil\) and \(\ell_{i+1}:=h_i^\kappa\), with \(\kappa\) as in Lemma~\ref{lem:62}, enlarged if necessary so that \((q\kappa)^{-1}<1-\varepsilon/2\). Then \(B(o,\ell_i^q)\subset\BG(o,h_i)\) and \(\log\ell_{i+1}\ge q\kappa\log\ell_i\); and with \(c':=\kappa\log(2C_d)/(q\kappa-1)\) we have \(\log\ell_{i+1}+c'\le q\kappa(\log\ell_i+c')\). Hence \(c(q\kappa)^i\le\log\ell_i\le C(q\kappa)^i\).

Assume first that \(\diam K\ge16\ell_2\), let \(n\ge2\) be the largest integer with \(16\ell_n\le\diam K\), and let \(K_i:=K\cap B(o,3\ell_i)\). Run Wilson's algorithm with roots \(K\cup\gamma\), enumerating the vertices of \(B(o,3\ell_1+\lmax)\) first, then for \(i=2,\dots,n\) in turn the remaining vertices of \(B(o,3\ell_i+\lmax)\), and then the remaining vertices. Call the walks started in \(B(o,3\ell_i+\lmax)\) the walks up to scale \(\ell_i\); they determine \(\cL(K_i)\). As in \cite[\S6.2]{br}, given these walks, the remaining walks carry out Wilson's algorithm with roots \(A\cup\Gamma\), where \(A\) is \(K\) together with the branches joined to \(K\) and \(\Gamma\) is \(\gamma\) together with the other branches, so the set of vertices joined to \(\gamma\) has conditional law \(\nu_{A,\Gamma}\).

\emph{Step~1.} For \(1\le i<n\), the probability that some walk up to scale \(\ell_i\) leaves \(B(o,\ell_i^q)\) before it stops is at most \(C\ell_i^{-1}\). Indeed, \(K\) is connected, contains \(o\), and has a vertex outside \(B(o,\ell_i^q)\), because \(\diam K\ge16\ell_n\ge16\ell_{i+1}\ge16\ell_i^q\). Each walk stops at the latest when it first visits \(K\), so by Proposition~\ref{prop:beurling} with \(r=3\ell_i+\lmax\) and \(R=\ell_i^q\), given the earlier walks, it leaves \(B(o,\ell_i^q)\) first with probability at most \(C\ell_i^{-\delta(q-1)}=C\ell_i^{-3}\). There are at most \(C\ell_i^2\) walks up to scale \(\ell_i\).

\emph{Step~2.} For \(2\le i\le n\),
\[
\E\bigl[\cL(K_i)^{-1}\bigr]\le(1-\varepsilon/2)\,\E\bigl[\cL(K_{i-1})^{-1}\bigr]+\frac{8}{c_G\log\ell_i}+C\ell_{i-1}^{-1}.
\]
Since \(K_{i-1}\subset K_i\) and \(o\in K_{i-1}\) has a neighbour in \(\gamma\), we have \(\cL(K_i)^{-1}\le\cL(K_{i-1})^{-1}\le1\). On the event that the walks up to scale \(\ell_{i-1}\) stay in \(B(o,\ell_{i-1}^q)\subset\BG(o,h_{i-1})\), the root sets after these walks satisfy \(K\subset A\subset K\cup\BG(o,h_{i-1})\) and \(\gamma\subset\Gamma\), and Lemma~\ref{lem:62} with \(h=h_{i-1}\) and \(\ell=\ell_i=h^\kappa\) (note \(\diam K\ge16\ell_i\)) shows that, given these walks, \(\cL(K_i)^{-1}\le8/(c_G\log\ell_i)\) with probability at least \(\varepsilon/2\). So the conditional mean of \(\cL(K_i)^{-1}\) is at most \((1-\varepsilon/2)\cL(K_{i-1})^{-1}+8/(c_G\log\ell_i)\) on this event, and Step~1 bounds the probability of its complement.

\emph{Step~3.} The last two terms in Step~2 are at most \(C(q\kappa)^{-i}\), and \((q\kappa)^{-1}<1-\varepsilon/2\). Iterating Step~2 from \(\cL(K_1)^{-1}\le1\) gives
\[
\E_{\nu_{K,\gamma}}\bigl[\cL(K)^{-1}\bigr]\le\E\bigl[\cL(K_n)^{-1}\bigr]\le C(1-\varepsilon/2)^n=C(q\kappa)^{-an},\qquad a:=\frac{-\log(1-\varepsilon/2)}{\log(q\kappa)}.
\]
By the choice of \(n\), \(\log(\diam K+2)\le\log(16\ell_{n+1}+2)\le C(q\kappa)^n\), which proves the bound. Since \(\cL(K)\ge1\), increasing \(C\) covers the case \(\diam K<16\ell_2\).
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Fix a vertex \(o\) and an integer \(r\ge2\). By periodicity there is a vertex \(z_r\) with \(|z_r-o|\in[r,r+C]\). Let \(\pi_r\) be a geodesic from \(o\) to \(z_r\), let \(N(o)\) be the set of neighbours of \(o\), and let
\[
S:=\{o\}\cup N(o)\cup\{z_r\},\qquad U_r:=\{o\}\cup N(o)\cup\pi_r.
\]
Then \(U_r\) is connected and contains \(S\), and by Lemma~\ref{lem:coarse}(a), \(|U_r|\le Cr\) and \(U_r\subset B(o,C_1r)\). Let \(V_N:=\Bh(o,N)\), let \(T_N\) be the uniform spanning tree of the wired graph of \(V_N\), oriented toward its sink \(s_N\), and let \(L_N\) be the count \(L_{T_N}\) of \cite[\S2.1]{br} for this \(S\): the number of edges of \(G\) from \(\MinSt(T_N,S)\) to vertices outside the past of the common ancestor of \(S\), with \(L_N:=\infty\) if the common ancestor is \(s_N\).

\begin{proposition}[{\cite[Proposition~3.1]{br} on \(G\)}]\label{prop:reduction}
There is \(C<\infty\) such that every real \(M\ge2C_1r\) satisfies
\[
\mu_G(\rho_o>M)\le\limsup_{N\to\infty}\E\bigl[L_N^{-1}\bigr]+Cr(M-C_1r)^{-\delta^\dagger/2}.
\]
\end{proposition}

\begin{proof}
The proof of \cite[Proposition~3.1]{br} in \cite[\S4]{br} goes through on the wired graph of \(V_N\), for \(N\) so large that \(B(o,M+\lmax)\subset V_N\), with the changes listed in Table~\ref{tab:inventory}. In \cite[Lemma~4.1]{br}, the origin starts with \(\deg(o)\) grains, stability means \(\eta(x)\le\deg(x)-1\), and \((U\eta)(x)=\eta(x)-\deg(x)+\deg(x,\Omega)\). The wave facts of \cite[\S2.2, Definition~1, Lemma~2.7 and Corollary~2.8]{bhj} used in \cite[\S4.1]{br} are stated for an arbitrary finite connected graph; with them, the avalanche of a recurrent \(\eta'\) with \(\eta'(o)=\deg(o)-1\) decomposes into waves, the last wave misses a neighbour of \(o\), and \cite[(4.1)]{br} holds with \([-M,M]^2\) replaced by \(B(o,M)\). The count \cite[(4.2)]{br} is unchanged. In \cite[(4.3)]{br}, every set that contains \(o\) and misses a vertex of \(S\) has an edge \(xy\) of \(G\) on its boundary with \(x\) in the set and \(x,y\in U_r\), because \(U_r\) is connected and contains \(S\); so the sum runs over \(x\in U_r\). In \cite[Lemma~4.2]{br}, \(N(o)\subset S\), and a burned vertex \(x\ne o\) has at least \(\deg(x)\) grains once its neighbours burned at earlier steps have toppled. Hence, for \(N\) large,
\[
\mu_N(\rho_N>M)\le\E\bigl[L_N^{-1}\bigr]+\sum_{x\in U_r}P\bigl(\Past_{T_N}(x)\not\subset B(o,M)\bigr),
\]
where \(\mu_N\) is the uniform measure on recurrent sandpiles of the wired graph of \(V_N\) and \(\rho_N\) is the radius of the avalanche there. The events \(\{\rho_o\le M\}\) on \(G\) and \(\{\rho_N\le M\}\) on \(V_N\) are determined by the heights in \(B(o,M+\lmax)\) in the same way, so Lemma~\ref{lem:oneend}(b) gives \(\mu_G(\rho_o>M)=\lim_N\mu_N(\rho_N>M)\). By Lemma~\ref{lem:oneend}(c), each term of the sum converges to \(P(\Past_T(x)\not\subset B(o,M))\), which is at most \(P(\Past_T(x)\not\subset B(x,M-C_1r))\le C(M-C_1r)^{-\delta^\dagger/2}\) by Lemma~\ref{lem:past}, since \(|x-o|\le C_1r\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The measure \(\mu_G\) exists by Lemma~\ref{lem:oneend}(b). Let \(N\) be large and suppose that the common ancestor of \(S\) in \(T_N\) is not \(s_N\). Let \(K:=\MinSt(T_N,S)\), and let \(\gamma:=\Gamma_N\) be the union of \(V\setminus V_N\) and the set of vertices that follow the common ancestor on its path to \(s_N\), as in \cite[Lemma~3.3]{br}. The set \(V\setminus V_N\) is connected by Lemma~\ref{lem:coarse}(c), so \(\gamma\) is connected; it has finite complement and contains a neighbour of the common ancestor, which lies in \(K\). By \cite[Lemma~3.3]{br}, \(\gamma\cap K=\emptyset\), and the conditional law of \(L_N\) given \(K\) and the path from the common ancestor to \(s_N\) is the law of \(\cL(K)\) under \(\nu_{K,\gamma}\). Since \(K\) contains \(o\) and \(z_r\), \(\diam K\ge r\). Since also \(L_N^{-1}=0\) when the common ancestor is \(s_N\), Proposition~\ref{prop:multiscale} gives \(\E[L_N^{-1}]\le C(\log(r+2))^{-a}\) for all large \(N\). With Proposition~\ref{prop:reduction},
\[
\mu_G(\rho_o>M)\le C\bigl(\log(r+2)\bigr)^{-a}+Cr(M-C_1r)^{-\delta^\dagger/2}\qquad(M\ge2C_1r).
\]
Take \(r:=\lfloor M^{\delta^\dagger/4}\rfloor\). Since \(\delta^\dagger\le1\), we have \(r\le M^{1/4}\), so for \(M\) larger than some \(M_0\) we have \(r\ge2\), \(M\ge2C_1r\) and \(M-C_1r\ge M/2\). The right side is then at most \(C(\log M)^{-a}+CM^{-\delta^\dagger/4}\le C(\log(M+2))^{-a}\). Increasing \(C\) covers \(M<M_0\). The constants depend on \(o\) only through its orbit. Letting \(M\to\infty\) shows that \(\rho_o<\infty\), that is, \(\eta+\delta_o\) stabilizes, for \(\mu_G\)-almost every \(\eta\).
\end{proof}

\begin{remark}[What almost sure finiteness needs]\label{rem:as}
Almost sure finiteness alone does not need Lemmas~\ref{lem:reentry}, \ref{lem:ustpath} and~\ref{lem:past}. Indeed, by Lemma~\ref{lem:oneend}(a) every past is finite, so for fixed \(r\) the sum over \(x\in U_r\) in the proof of Proposition~\ref{prop:reduction} tends to zero as \(M\to\infty\), and \(\mu_G(\rho_o=\infty)\le C(\log(r+2))^{-a}\) for every \(r\). Proposition~\ref{prop:multiscale} still uses Proposition~\ref{prop:beurling}, the closed walks of Lemma~\ref{lem:walks} and Proposition~\ref{prop:variance}.
\end{remark}

\section{Remarks}\label{sec:remarks}

\subsection{Graphs outside the class}

J\'arai's survey records that on \(\Z\times G_0\), with \(G_0\) a finite connected graph, the wired spanning forest is a single tree with two ends \cite[p.~58]{j18}, and avalanches are not finite in general \cite[p.~61]{j18}: when \(G_0\) is a single vertex the limiting measure is concentrated on the configuration \(\eta\equiv1\), at which every vertex topples infinitely often, and when \(G_0\) has at least two vertices the finite-volume measures have two distinct ergodic limit points, under each of which infinite avalanches have positive probability. When \(G_0\) is planar, for example a path, \(\Z\times G_0\) is a plane strip that is periodic under a group of translations of rank one only. It is therefore not \(\Lambda\)-periodic, and the proof fails at its first steps: there are no closed walks around large parallelograms (Lemma~\ref{lem:walks}), the outer faces are unbounded (Lemma~\ref{lem:dual}), so the dual has vertices of infinite degree and \cite[Theorem~10.36]{lp} does not apply, the Beurling estimate fails because the walk can leave a large ball along the strip on the side opposite to a long connected set, and the one-end property of Lemma~\ref{lem:oneend}(a) fails.

The comb, with vertex set \(\Z\times\Z_{\ge0}\), the horizontal edges of \(\Z\times\{0\}\) and all vertical edges, is likewise periodic under horizontal translations only. It is a tree, so its uniform spanning tree is the comb itself, which has infinitely many ends; Lemmas~\ref{lem:walks}, \ref{lem:dual} and~\ref{lem:oneend}(a) all fail. We make no claim about avalanches on the comb.

\subsection{Scope}

The hypothesis concerns an embedding: \(\Lambda\) acts by translations of a proper embedding of \(G\). The proof uses this in the harmonic coordinate \(\chi(v+\lambda)=\chi(v)+\lambda\) (Lemma~\ref{lem:fclt}), in the construction of the closed walks \(W_j\) from translates of two fixed paths (Lemma~\ref{lem:walks}), in the uniformity over starting points in Lemma~\ref{lem:loop}, and in the equivariant choice of the dual (Lemma~\ref{lem:dual}). An abstract planar graph with a free cofinite action of \(\Z^2\) by automorphisms is not covered as stated; it would first need an embedding in which the action is by translations, a question we do not address. Nonplanar \(\Z^2\)-periodic graphs, such as the square lattice with both diagonals in every face, are not covered either: planarity enters the Beurling estimate through (T1)--(T3), the energy bound of Proposition~\ref{prop:onescale}, the dual cycle in Lemma~\ref{lem:past}, and the square tilings of \cite[\S7]{br}. Finally, we assumed \(G\) simple only because \cite[Theorem~10.36 and \S10.3]{lp} are stated for simple graphs; all other steps hold for multigraphs without loops, and we apply them to \(G^\dagger\), which may have multiple edges.

\subsection{Exponents on the square lattice}\label{rem:exponents}

On \(\Z^2\), Kesten's estimate allows \(\delta=\delta^\dagger=1/2\). Then Lemma~\ref{lem:reentry} gives \(Ck^{-1/2}\), against \(Ck^{-1}\) in \cite[Lemma~2.4]{bm}. Lemma~\ref{lem:ustpath} gives \(CR^{-1/4}\), against \(CR^{-1/3}\) in \cite[Lemma~2.6]{bm}, which combines the reentry bound \(k^{-1}\) with the Beurling bound \(k^{-1/2}\) by splitting at \(k^{2/3}\); with two exponents equal to \(\delta\), the best split is at \(k^{1/2}\) and gives \(k^{-\delta/2}\). Consequently Lemma~\ref{lem:past} gives \(CM^{-1/4}\) against \(C(M-r)^{-1/3}\) in \cite[Lemma~4.3]{br}, the final choice is \(r=\lfloor M^{1/8}\rfloor\) against \(\lfloor M^{1/6}\rfloor\) in \cite{br}, and the windows between scales are \(\ell^7\) against \(\ell^6\). None of this changes the form of \eqref{eq:main}, whose exponent \(a\) is not explicit in either proof. As Bou-Rabee notes \cite[\S1.3.1]{br}, physical predictions for \(\Z^2\) suggest a much smaller tail, of order \(M^{-1/2}\).

\appendix
\section{The ancillary check of the reentry lemma}\label{app:check}

The ancillary file
\begin{center}\small\texttt{pei-2026-sandpile-avalanches-periodic-plane-graphs-persistence-check.py}\end{center}
(Python~3, standard library only, fixed seed) checks Steps~1 and~2 of the proof of Lemma~\ref{lem:reentry} on sampled walks. It is a sanity check of the combinatorics of loop erasure; the proof does not depend on it.

The script runs simple random walk from the origin \(x=0\) on three periodic plane graphs drawn in \(\Z^2\) coordinates: the square lattice, the brick wall (a drawing of the honeycomb lattice), and the triangular lattice (the square lattice with one diagonal in every unit square). For \((n,k)\in\{(1,2),(1,3),(1,4),(2,2)\}\) and \(K=\{v:|v|>4kn\}\), it records the excursion times \(\tau_j,\rho_j\), computes \(\zeta=\LE(S[0,\xi])\) and each \(\Lambda_j\) from the last-visit description, and asserts on every path:
\begin{enumerate}
\item[(A)] on \(\mathcal R\), with \(y\) the first vertex of \(\zeta\) outside \(B_{kn}\), the last-visit time \(t_y\) lies in \([\tau_{j_0},\rho_{j_0})\) for some \(j_0\le J\), \(\Lambda_{j_0}=\zeta[0..y]\), and \(\mathcal G_{j_0}\) holds;
\item[(B)] persistence: if \(\mathcal G_j\) holds and \(\rho_{j+1}<\xi\), then \(\Lambda_{j+1}=\Lambda_j\) and \(\mathcal G_{j+1}\) holds;
\item[(C)] \(\mathcal R\subset\mathcal G_J\).
\end{enumerate}
One run, which takes about a second, produced the output below. Each entry gives the number of \(\mathcal R\)-events, in parentheses the number of those with \(J>j_0\), and the frequency of \(\mathcal R\).
\begin{center}
\small
\begin{tabular}{@{}lrlll@{}}
\toprule
\((n,k)\) & Walks & Square & Brick wall & Triangular\\
\midrule
\((1,2)\) & 3000 & 176 (56) 0.0587 & 200 (71) 0.0667 & 206 (66) 0.0687\\
\((1,3)\) & 2000 & 58 (11) 0.0290 & 73 (22) 0.0365 & 63 (13) 0.0315\\
\((1,4)\) & 1500 & 22 (1) 0.0147 & 30 (7) 0.0200 & 31 (3) 0.0207\\
\((2,2)\) & 800 & 41 (13) 0.0512 & 58 (20) 0.0725 & 39 (13) 0.0488\\
\bottomrule
\end{tabular}
\end{center}
In total there were 21900 walks and 997 \(\mathcal R\)-events, 296 of them with \(J>j_0\). All assertions passed. In the 296 events with \(J>j_0\), the walk returned to \(B_n\) after the excursion that created \(\Lambda_{j_0}\), so persistence (B) was used. The empirical frequency of \(\mathcal R\) decreases in \(k\) on all three graphs, as Lemma~\ref{lem:reentry} requires.


{\small\begin{thebibliography}{99}

\bibitem{aj04}
Siva R. Athreya and Antal A. J\'arai.
\newblock Infinite volume limit for the stationary distribution of Abelian sandpile models.
\newblock \emph{Communications in Mathematical Physics}, 249(1):197--213, 2004.
\newblock \doi{10.1007/s00220-004-1080-0}.

\bibitem{btw87}
Per Bak, Chao Tang, and Kurt Wiesenfeld.
\newblock Self-organized criticality: An explanation of the \(1/f\) noise.
\newblock \emph{Physical Review Letters}, 59(4):381--384, 1987.
\newblock \doi{10.1103/PhysRevLett.59.381}.

\bibitem{bm}
Martin T. Barlow and Robert Masson.
\newblock Spectral dimension and random walks on the two dimensional uniform spanning tree.
\newblock \emph{Communications in Mathematical Physics}, 305(1):23--57, 2011.
\newblock \doi{10.1007/s00220-011-1251-8}. \arxiv{0912.4765v1}; page numbers refer to this version.

\bibitem{blps01}
Itai Benjamini, Russell Lyons, Yuval Peres, and Oded Schramm.
\newblock Uniform spanning forests.
\newblock \emph{The Annals of Probability}, 29(1):1--65, 2001.
\newblock \doi{10.1214/aop/1008956321}.

\bibitem{bhj}
Sandeep Bhupatiraju, Jack Hanson, and Antal A. J\'arai.
\newblock Inequalities for critical exponents in \(d\)-dimensional sandpiles.
\newblock \emph{Electronic Journal of Probability}, 22:1--51, 2017.
\newblock \doi{10.1214/17-EJP111}. \arxiv{1602.06475v2}.

\bibitem{br}
Ahmed Bou-Rabee.
\newblock Sandpile avalanches in two dimensions are finite.
\newblock \arxiv{2610.13940v2}, 2026. Locators refer to version~2.

\bibitem{cs95}
Thierry Coulhon and Laurent Saloff-Coste.
\newblock Vari\'et\'es riemanniennes isom\'etriques \`a l'infini.
\newblock \emph{Revista Matem\'atica Iberoamericana}, 11(3):687--726, 1995.
\newblock \doi{10.4171/RMI/190}.

\bibitem{delmotte99}
Thierry Delmotte.
\newblock Parabolic Harnack inequality and estimates of Markov chains on graphs.
\newblock \emph{Revista Matem\'atica Iberoamericana}, 15(1):181--232, 1999.
\newblock \doi{10.4171/RMI/254}.

\bibitem{dhar90}
Deepak Dhar.
\newblock Self-organized critical state of sandpile automaton models.
\newblock \emph{Physical Review Letters}, 64(14):1613--1616, 1990.
\newblock \doi{10.1103/PhysRevLett.64.1613}.

\bibitem{ek86}
Stewart N. Ethier and Thomas G. Kurtz.
\newblock \emph{Markov Processes: Characterization and Convergence}.
\newblock Wiley, 1986.
\newblock \doi{10.1002/9780470316658}.

\bibitem{j18}
Antal A. J\'arai.
\newblock Sandpile models.
\newblock \emph{Probability Surveys}, 15:243--306, 2018.
\newblock \doi{10.1214/14-PS228}. \arxiv{1401.0354v3}; page numbers refer to this version.

\bibitem{jr08}
Antal A. J\'arai and Frank Redig.
\newblock Infinite volume limit of the Abelian sandpile model in dimensions \(d\ge3\).
\newblock \emph{Probability Theory and Related Fields}, 141(1--2):181--212, 2008.
\newblock \doi{10.1007/s00440-007-0083-0}.

\bibitem{jw14}
Antal A. J\'arai and Nicol\'as Werning.
\newblock Minimal configurations and sandpile measures.
\newblock \emph{Journal of Theoretical Probability}, 27(1):153--167, 2014.
\newblock \doi{10.1007/s10959-012-0446-z}. \arxiv{1110.4523v2}.

\bibitem{kesten87}
Harry Kesten.
\newblock Hitting probabilities of random walks on \(\Z^d\).
\newblock \emph{Stochastic Processes and their Applications}, 25:165--184, 1987.
\newblock \doi{10.1016/0304-4149(87)90196-7}.

\bibitem{lawler80}
Gregory F. Lawler.
\newblock A self-avoiding random walk.
\newblock \emph{Duke Mathematical Journal}, 47(3):655--693, 1980.
\newblock \doi{10.1215/S0012-7094-80-04741-9}.

\bibitem{lawler20}
Gregory F. Lawler.
\newblock The infinite two-sided loop-erased random walk.
\newblock \emph{Electronic Journal of Probability}, 25:1--42, 2020.
\newblock \doi{10.1214/20-EJP476}. \arxiv{1802.06667v1}.

\bibitem{lp}
Russell Lyons and Yuval Peres.
\newblock \emph{Probability on Trees and Networks}.
\newblock Cambridge University Press, 2016.
\newblock \doi{10.1017/9781316672815}. Locators refer to the online version of 17 January 2026.

\bibitem{maehara84}
Ryuji Maehara.
\newblock The Jordan curve theorem via the Brouwer fixed point theorem.
\newblock \emph{The American Mathematical Monthly}, 91(10):641--643, 1984.
\newblock \doi{10.1080/00029890.1984.11971517}.

\bibitem{masson09}
Robert Masson.
\newblock The growth exponent for planar loop-erased random walk.
\newblock \emph{Electronic Journal of Probability}, 14:1012--1073, 2009.
\newblock \doi{10.1214/EJP.v14-651}.

\bibitem{pemantle91}
Robin Pemantle.
\newblock Choosing a spanning tree for the integer lattice uniformly.
\newblock \emph{The Annals of Probability}, 19(4):1559--1574, 1991.
\newblock \doi{10.1214/aop/1176990223}.

\bibitem{wilson}
David Bruce Wilson.
\newblock Generating random spanning trees more quickly than the cover time.
\newblock In \emph{Proceedings of the Twenty-Eighth Annual ACM Symposium on Theory of Computing}, pages 296--303. ACM, 1996.
\newblock \doi{10.1145/237814.237880}.

\end{thebibliography}
}
\end{document}